\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,textwidth=159mm,textheight=246mm,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F64}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Hgt}{\mathrm{ht}}
\newcommand{\vol}{\operatorname{vol}}
\allowdisplaybreaks[2]

\title[The strong nonmonic van der Waerden problem]{The strong van der Waerden problem\\ for nonmonic polynomials}
\hypersetup{pdftitle={The strong van der Waerden problem for nonmonic polynomials},
pdfsubject={Galois groups, binary forms and tame ramification},
pdfkeywords={enumerative Galois theory, discriminants, binary forms, square sieve}}
\author{Khai-Hoan Nguyen-Dang}
\date{}
\begin{document}
\begingroup\setbox0=\hbox{\small $x_{i_j}$}\endgroup
\begin{abstract}
We count integer polynomials of fixed degree $n\ge3$ and height
at most $H$ that have a repeated root or whose Galois group over
$\Q$ is smaller than $S_n$. Allowing the leading coefficient to
vary, we obtain $c_nH^n+O_n(H^{n-1/3000})$ such polynomials, with
an explicit constant $c_n>0$. All but $O_n(H^{n-1/3000})$ have a
unique rational root, which is simple, and an irreducible cofactor
with Galois group $S_{n-1}$. In degree four we obtain a second term
of order $H^3\log H$ and bound the number of irreducible $A_4$
quartics by $O_\eps(H^{5/2+\eps})$.

The proof counts binary forms for which the primes $p>n$ at
which inertia acts by a transposition have small product. For
quintics we use the first subdiscriminant to construct a surface
of degree twelve. For $n\ge6$ we estimate Fourier correlations of
the discriminant character and improve the error term to
$O_n(H^{n-1/62}(\log H)^3)$.

\end{abstract}
\maketitle

\section{Introduction}

Fix $n\ge3$ and $H\ge2$. Consider
\[
 f(X)=a_0 X^n+\cdots+a_n\in\Z[X],\qquad
 a_0\ne0,\qquad \Hgt(f):=\max_i|a_i|\le H.
\]
We count coefficient vectors, including both signs and all contents.
The height of any polynomial or binary form is the maximum absolute
value of its coefficients. Throughout, irreducibility means irreducibility
over $\Q$. Let $E_n(H)$ count the polynomials with a repeated root or with Galois
group on the $n$ distinct roots different from $S_n$. Let $U_n(H)$ count
those among them that are irreducible over $\Q$.

\begin{theorem}\label{strong}
For each fixed $n\ge3$,
\[
 U_n(H)\ll_n H^{n-\delta},\qquad
 E_n(H)=c_nH^n+O_n(H^{n-\delta}),\qquad \delta=1/3000.
\]
For $n\ge6$ one may replace $H^{n-\delta}$ throughout by
$H^{n-1/62}(\log H)^3$. The leading constant is given by the convergent sum
\begin{equation}\label{constant}
 c_n=\sum_{\substack{u>0,\ v\in\Z\\(u,v)=1}}
 \vol_n\{g\in\R[X]_{<n}:\Hgt((uX+v)g)\le1\}>0
\end{equation}
in coefficient coordinates. Apart from $O_n(H^{n-\delta})$ exceptions,
the polynomials counted by $E_n(H)$ have a unique rational root, of
multiplicity one, and an irreducible cofactor with group $S_{n-1}$.
\end{theorem}

In 1936 van der Waerden \cite{vdW} counted exceptional polynomials
with varying leading coefficient. He suggested that for $n>2$
their frequency should be asymptotic to that of reducible polynomials,
because irreducible exceptions seemed much rarer. For the original
wording and its interpretation see \cite[\S1.1]{AC}.

Much of the subsequent work concerned monic polynomials. In that
family the reducible count is asymptotic to a constant times
$H^{n-1}$ by Chela \cite{Chela}. Following Knobloch \cite{Kn},
Gallagher \cite{Gal} and Dietmann \cite{Diet}, Bhargava \cite{Bh}
proved an upper bound of this order for the entire exceptional set.
He also observed that his argument gives $E_n(H)\ll_n H^n$ in
the full box. Chow and Dietmann \cite{CD,CD2} had obtained a
power saving for irreducible monic cubics and quartics.
For reducibles with varying leading coefficient see Kuba \cite{Kuba}
and the asymptotic of Dubickas \cite{Dub,Dub2}.

Anderson, Chow, Dietmann, Hokken, Koymans, Lemke Oliver, Sawin and
Shusterman \cite[\S6]{AC} formulate the strong nonmonic problem as
$U_n(H)=o(H^n)$. Their Theorem~6.3 gives a saving of $1/440$ for
$n\ge40$, and their Theorems~1.5 and~6.2 give savings tending
to $1/14$ as $n\to\infty$. Theorem~\ref{strong} gives a power saving in every degree.

\subsection{Ramification}
Let $F\in\Z[X,Z]_n$ be a separable binary form of degree $n$,
with coefficient sup norm $\|F\|$ and discriminant $\Delta(F)$.
The projective roots define an \'etale algebra over $\Q$, one field
for each Galois orbit. Write $D_F$ for the product of their absolute
field discriminants. Put
\[
 R_n(F)=\prod_{\substack{p>n\\v_p(D_F)=1}}p,\qquad
 B_n(H;r)=\#\{F:\|F\|\le H,\ \Delta(F)\ne0,\ R_n(F)=r\}.
\]
The primes in this product are precisely the primes $p>n$ at which
inertia acts through a single transposition. Reducible forms and roots
at infinity are allowed. The empty product is one.

\begin{theorem}\label{ramprod}
For each fixed $n\ge3$,
\begin{equation}\label{ramshort}
 \sum_{r\le H^{1/3000}} B_n(H;r)\ll_n H^{n-1/3000}.
\end{equation}
For $n\ne5$ we also have, uniformly in positive integers $r$,
\begin{equation}\label{rambound}
 B_n(H;r)\ll_{n,\eps}
 \begin{cases}
 H^{2+\eps} & n=3,\\
 H^{3.68+\eps} & n=4,\\
 H^{n-1/62}(\log H)^3 & n\ge6 .
 \end{cases}
\end{equation}
In the last line the implied constant depends only on $n$.
\end{theorem}

Why count these primes? A primitive permutation group containing a
transposition is the full symmetric group. Thus every irreducible
exception with primitive action has $R_n=1$. Theorem~\ref{ramprod}
also applies to forms with group $S_n$. It says that few of them
have all their transposition primes confined to a set with small
product. In degrees three and four we can say more about the exceptional set.

\begin{theorem}\label{thm:low}
We have $U_3(H)=H^{2+o(1)}$ and
$E_3(H)=c_3H^3+O_\eps(H^{2+\eps})$. The number of irreducible quartics
with group $A_4$ is $O_\eps(H^{5/2+\eps})$. Moreover,
\begin{align*}
 U_4(H)&=c_{D_4} H^3\log H+O(H^3\sqrt{\log H}),\\
 E_4(H)&=c_4H^4+(c_{D_4}+c_{2,2})H^3\log H+O(H^3\sqrt{\log H}).
\end{align*}
Here $c_{D_4}$ is the leading constant in \cite[Theorem~A]{D4}.
With $d\omega$ denoting surface area on the Euclidean unit sphere
of real quadratics in coefficient coordinates,
\begin{equation}\label{twotwo}
 c_{2,2}=\frac{1}{4\zeta(3)}
 \int_{S^2}\vol_3\{h\in\R[X]_{\le2}:\Hgt(gh)\le1\}\,d\omega(g)>0 .
\end{equation}
\end{theorem}

Thus irreducible dihedral quartics and products of two irreducible
quadratics both contribute to the second term. The main difficulty
in passing from the dihedral count to $U_4(H)$ is to bound the
$A_4$ count. We do so by a descent on the cubic resolvent. For a root $\alpha$ we introduce a lattice index $b_\alpha$ whose
fourth power divides the quartic invariant $I$. Splitting the count
according to this index lets us use both field estimates of Wang
and Xiao in \eqref{fields}. The results of \cite{D4,WX} enter only
in Theorem~\ref{thm:low}. We give separate upper bounds sufficient
for Theorems~\ref{strong} and~\ref{ramprod}.

\subsection{Outline of the proof}
Suppose $n\ge4$ and a prime $p>n$ occurs to odd order in $\Delta(F)$
without dividing $R_n(F)$. By \eqref{inertia} the reduction of $F$
is zero or has at most $n-3$ distinct projective roots. This condition
has codimension three. It allows us to pass from bounds for a single
discriminant squareclass to bounds with prescribed ramification.
For the related problem of square discriminants see \cite{BBM}.

\emph{The quintic surface.}
Let $s$ be the signed squarefree part of $\Delta(F)$ and
$Y=\sqrt{s\Delta(F)}$. We count lifts of double roots modulo $p^2$
together with triple roots and pairs of double roots at other
primes. For the primitive irreducible quintics left to count,
the part $m$ of $Y$ supported on primes $p\le H$ is at most
$H^{.13}$. Distinguishing rational from conjugate double roots
shows that $Y/m$ is squarefree. At each prime dividing $Y/m$ the
reduction has at most three distinct roots, so $Y/m$ divides
the first subdiscriminant $V$.

Thus $u=V/Y$ satisfies $mu\in\Z$. On suitable affine planes in
coefficient space, the equation $s\Delta u^2=V^2$ defines a
geometrically integral surface of degree twelve. Keeping $m$ as
a projective coordinate lets us apply Salberger's determinant method
\cite[Theorem~1.2]{Sal} with unequal height bounds. A quadratic
norm gives a plane curve of degree $O(H^{.49})$. We use
\cite[Theorem~2, (27)]{BCN} on its nonlinear components and
ramification on $\PP^1$ to exclude lines on which the square
condition is automatic.

\emph{The higher degrees.}
For $n\ge6$ we prove, uniformly in $s\in\Z\setminus\{0\}$,
\[
 \#\{F\in\Z[X,Z]_n:\|F\|\le H,\ s\Delta(F)
       \text{ is a nonzero square}\}
 \ll_n H^{n-1/62}(\log H)^3 .
\]
Proposition~\ref{allforms} gives the same estimate with $H$ replaced
by $H/d$ in each residue class modulo $d\le H^{3/5}$. This dependence
on $d$ makes the sum over the codimension-three conditions converge.

The square sieve of Anderson et al.\ \cite[Theorems~1.4 and~6.2]{AC}
requires a uniform bound $O(p^{-\tau})$ for normalized twisted
M\"obius correlations with $\tau>4n/(n+2)$. For sextics,
square-root cancellation gives exactly the threshold $\tau=3$. Working with all
$n+1$ coefficients, we ask how often the same frequency can be
exceptional at several primes.

Our sieve correlates the quadratic characters of $\Delta(F)$ and
$\Delta(F+h)$ against a linear phase. A symmetric hyperplane section
of $(\PP^1)^n$ controls a fourth Fourier moment, and completion in
seven directions gives bounds for short averages over $h$. At infinity
$F$ and $F+h$ coincide. We move their common root clusters by local
holomorphic flows and use \'etale cohomology to identify possible
exceptional frequencies. Quantitative sheaf theory \cite{QST} bounds
the Betti numbers uniformly in the prime. Averaging over primes
separates conditions that arise only upon reduction from those
that persist in characteristic zero.

\emph{Organization of the paper.}
Section~\ref{prelims} deduces Theorem~\ref{strong} from
Theorem~\ref{ramprod} and proves Theorem~\ref{thm:low} on cubics
and quartics. Sections~\ref{mark} and~\ref{recover} treat quintics
by passing from lattices defined by repeated roots to rational
points on surfaces of degree twelve. The argument for $n\ge6$ is independent of the quintic case.
Section~\ref{localapp} gives the Fourier estimates and describes
the exceptional frequencies. Section~\ref{sieveapp} combines these
estimates with the square sieve to complete the proof of
Theorem~\ref{ramprod}.

\section{General reductions and the cases of degree three and four}\label{prelims}

We first count reducible polynomials and irreducible ones with
imprimitive action. The remaining problem concerns ramification.
We give the local argument in all degrees before turning to the
cubic and quartic estimates.

Throughout, constants may depend on $n$. We write $H^{o(1)}$ in
upper bounds for a loss $O_\eps(H^\eps)$ for every $\eps>0$.
Norms of coefficient vectors are sup norms. For polynomials of bounded
degree over $\C$,
\begin{equation}\label{mult}
 \Big\|\prod_i f_i\Big\|\asymp_n\prod_i\|f_i\|\qquad
 (\textstyle\sum_i\deg f_i=n),
\end{equation}
by compactness on the product of the unit spheres. We use the grid
bound $O(T^d)$ for a variety of bounded degree and dimension $d$ on
a product of coordinate sets of size $O(T)$. Slice each positive-dimensional
component in a nonconstant coordinate and apply B\'ezout. Degrees here and
below include all geometric components. Bounded complexity means a union
of boundedly many locally closed sets described by boundedly many
equations and inequations of bounded degree. In fixed dimension a degree
bound suffices for a closed set. Indeed, projection to a hypersurface
separates each component from any prescribed exterior point without
increasing its degree. Take products over the components and then a
basis of the space of equations of the resulting bounded degree.

\subsection{Reducible polynomials}
For a primitive factor $uX+v$ as in \eqref{constant}, let
$h=\max(u,|v|)$. Only $h\ll H$ occur by \eqref{mult}. The polytope
in \eqref{constant} has boundedly many faces and diameter $O(1/h)$.
Counting unit cubes meeting its dilated boundary, and excluding the
leading-coordinate hyperplane, gives the corresponding summand times
$H^n$ with error $O((1+H/h)^{n-1})$. There are $O(h)$ factors at height
$h$. Thus the series converges, its scaled tail costs $O(H^2)$, and
the error sums to $O(H^{n-1})$ with an extra logarithm for $n=3$.
For instance, the root zero alone contributes $2^n$ to $c_n$.

Two linear factors, possibly equal, cost
$O(H^{n-1}(T_1T_2)^{3-n})$ per dyadic pair of heights $T_1,T_2$,
by counting the factors and their cofactor using \eqref{mult}.
In the absence of a linear factor, Gauss's lemma and the same count
bound the reducibles by
\begin{equation}\label{reducible}
 \ll\sum_{2\le j\le n/2}\ \sum_{T\text{ dyadic}\ll H}
 T^{j+1}(H/T)^{n-j+1}\ll H^{n-1}\log(2H).
\end{equation}
Hence the reducible count is $c_nH^n+O(H^{n-1}\log^2(2H))$.
In degree four those with a rational root contribute
$c_4H^4+O(H^3)$. The other reducibles are products of irreducible quadratics.
We give a direct volume calculation for their main term.
See also \cite[Theorem~B]{D4} for the count with distinct quadratic
splitting fields and \cite[p.~311]{Dub2} for the logarithm.

Write $W(g)$ for the volume in \eqref{twotwo}, extended to nonzero
coefficient vectors by homogeneity of degree $-3$. Count ordered
pairs $g,h$ with $g$ primitive of either sign, $\|gh\|\le H$ and
$\deg g=\deg h=2$. Each product of two nonproportional
irreducible quadratics occurs four times. For fixed $g$ of height $t\ll H$,
the count is $H^3 W(g)+O((1+H/t)^2)$ by the same polytope argument,
so the errors sum to $O(H^3)$. Pairs with a reducible factor also
cost $O(H^3)$. Indeed at dyadic heights $T,U$ with $TU\ll H$ the
bound is
\[
 \ll T^2\log(2T)U^3+T^3U^2\log(2U)
\]
by counting split quadratics. For proportional factors we have
$h=kg$ with $|k|\ll H/t^2$, giving $O(H^{3/2})$ pairs.

On the unit sphere $W$ is Lipschitz by \eqref{mult}, since changing
$g$ by distance $\epsilon$ changes the norm $\|gh\|$ by a relative
$O(\epsilon)$ uniformly in $h$. Thus
\[
 \sum_{0<\|g\|\le X,\ g\in\Z^3}W(g)
 = \log X\int_{S^2} W(g)\,d\omega(g)+O(1).
\]
Indeed comparison with the integral over $1\le\|g\|\le X$ costs
$O(1/T)$ on a dyadic shell $T$, by unit cubes, and polar
coordinates give the displayed integral. Removing vectors of
degree below two costs $O(1)$ since their dyadic contribution is $O(1/T)$. M\"obius inversion for primitivity
multiplies the main term by $1/\zeta(3)$ with bounded error.
Taking $X$ a sufficiently large constant times $H$ and dividing
by four yields $c_{2,2}H^3\log H+O(H^3)$.

\subsection{Fields and blocks}
A root of a content-one irreducible polynomial has absolute Weil
height $O_n(H^{1/n})$, since the $n$th power of this height is the Mahler measure.
The root determines the polynomial up to sign. Thus by
\cite[Lemma~4.1, (4.2)]{Wid} on $\PP^1(K)$, uniformly over all
degree-$n$ fields $K$,
\begin{equation}\label{fieldcount}
 \#\{f:\Hgt(f)\le H,\ f\text{ irreducible of degree }n
         \text{ with a root in }K\}\ll_n H^2.
\end{equation}
Here and below a bound of exponent greater than one extends to all
contents by summation at height $H/m$ over positive $m$.
An imprimitive transitive action gives a proper intermediate field
of degree $d$ with relative degree $e$ above it, where $de=n$ and $d,e\ge2$,
by the block-stabilizer correspondence. Widmer's Theorem~1.1
\cite{Wid} therefore bounds the count for each such pair by
$O_n(H^{d+e})=O_n(H^{n/2+2})$.

For quartics we need a better bound. A short lattice argument,
related to the parametrization in \cite{D4}, gives
\begin{equation}\label{impbound}
 \#\{f:\deg f=4,\ \Hgt(f)\le H,\ f\text{ irreducible and imprimitive}\}
 \ll H^3\log H.
\end{equation}
Indeed, the two blocks give conjugate monic quadratic factors over
the quadratic field fixed by a block stabilizer. Their span is a rational plane in the space of
quadratics, as one sees by taking the trace and a scalar multiple
of the difference. Choose a basis $P,Q$ of the integral lattice in
this plane, with $P$ shortest and $Q$ reduced modulo $P$. For
Euclidean lengths $T\le U$ their inner product has absolute value
at most $T^2/2$. We have
\[
                    f=A P^2+B P Q+C Q^2,\qquad AC\ne0 .
\]
Here $A,B,C$ are integers. Indeed the lattice is saturated, so $P,Q$
remain independent modulo every prime. So do $P^2,PQ,Q^2$, since
$P/Q$ is nonconstant. Thus no prime can divide a least common
denominator. Irreducibility gives $AC\ne0$.

By compactness for pairs of unit vectors with angle bounded away
from zero and $\pi$, the same independence over $\R$ gives
\[
 |A|T^2,\ |B|TU,\ |C|U^2\ll H.
\]
In particular $U\ll\sqrt H$. In dyadic ranges for $T,U$ there are
$O(T^3)$ choices for $P$ and $O(TU^2)$ for $Q$, since the projection
of $Q$ on $\R P$ has length at most $T/2$. The latter volume bound
follows by thickening the cylinder by a unit cube. There are
$O(H^3/(TU)^3)$ coefficient triples. Summing $O(H^3 T/U)$ first
over $T\le U$ and then over $U$ proves \eqref{impbound}.

More precisely, the imprimitive groups $D_4,C_4,V_4$ contribute in all
\begin{equation}\label{imp}
 c_{D_4}H^3\log H+O(H^3\sqrt{\log H})
\end{equation}
by \cite[Theorem~A and Proposition~3.2]{D4}.

\subsection{The local indices}\label{ram}
Let $n\ge3$. We work with the homogenization
$F(X,Z)=Z^nf(X/Z)$ and its ordinary binary discriminant $\Delta(F)$.
If $F$ is nonzero modulo $p$, let $i_p$ be $n$ minus the number
of its distinct geometric projective roots. Put $i_p=n$ for the zero
form. For $2\le j\le n-1$ the condition $i_p\ge j$ describes a fixed
closed cone of codimension $j$. Projectively, it is a union of
images of products of at most $n-j$ projective lines, with
multiplicities prescribed. Partitions into $n-j$ parts attain
the stated dimension.

For separable $F$ and $p>n$ let $j_p=v_p(D_F)$. Then
\begin{equation}\label{inertia}
  j_p\le i_p,\qquad j_p\equiv v_p(\Delta(F))\pmod2 .
\end{equation}
Indeed $p>n$ implies tame cyclic inertia. The tame different
formula identifies $j_p$ with $n$ minus the number of inertia
orbits. Inertia preserves each cluster of equal reductions, since
it acts trivially on the residue field. Factoring over a local
splitting field into primitive linear forms and using Gauss's
lemma identifies these clusters with the projective reduction
of a primitive form. For zero reduction the inequality is automatic.
For the parity statement the signed discriminant of the \'etale
algebra agrees with $\Delta(F)$ modulo squares by change of
basis in the trace pairing. Indeed we can move the point at
infinity off the roots by a unimodular substitution, after which
the leading coefficient occurs to the even power $2n-2$.

If the action is primitive and different from $S_n$, we have
$j_p\ne1$ by Jordan's criterion.
Otherwise a generator of inertia acts by a transposition.
The graph whose edges correspond to its conjugates is connected
by primitivity, and its edges generate $S_n$.

We use a version of the geometric sieve of Ekedahl and Bhargava
\cite{Ek,Geom,Bh}. We include the short argument to specify its uniformity.
\begin{lemma}\label{ek}
Let $Z\subset\A^N_{\Z}$ be a fixed closed subscheme of generic codimension at least
$j\ge2$. In a box of side $O(H)$ with center of size $H^{O(1)}$,
consider one residue class modulo $D\le H$. The number of its points
reducing into $Z$ at some prime $p\nmid D$, $p\ge Y$, is
\[
 \ll H^{o(1)}(H/D)^N Y^{1-j}\qquad (1\le Y\le H/D),
\]
with constants allowed to depend on $Z$ and the box bounds.
\end{lemma}
\begin{proof}
Write $T=H/D$. For $Y\le p\le T$ complete residues to get
$O(T^N\sum_{p\ge Y}p^{-j})$. For $p>T$ we prove
$O(H^{o(1)}T^{N-j+1})$ by induction from the trivial case $j=1$.
By linear Noether normalization choose fixed integral coordinates
so that forgetting the last coordinate is finite on $Z$ over its
closed image of codimension at least $j-1$, outside finitely many primes.
Fixed denominators and exceptional primes are harmless, since the
latter matter only for bounded $Y$. Bases on the image in characteristic
zero cost $O(T^{N-j}T)$ by the grid bound. At each other base a
nonzero value of a fixed defining equation has size $H^{O(1)}$, hence
allows $O(\log H)$ primes. Each leaves $O(1)$ choices for the last
coordinate by finiteness and $p>T$. Apply induction to the bases
with threshold $T$.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{strong} from Theorem~\ref{ramprod}]
For primitive actions take $r=1$ by the graph argument above.
Use \eqref{ramshort} in degrees at most five and the last line of
\eqref{rambound} in higher degrees. Adding the imprimitive and
reducible counts proves both estimates.
Having proved the two estimates in every degree, we apply the
one for $E_{n-1}$ to bound exceptional
cofactors of a linear factor of height $h$ by $O((H/h)^{n-1})$ when
$n\ge4$. For $n=3$ the elementary count of split quadratics is
$O((H/h)^2\log(2H))$ by \eqref{mult} and summation over a primitive
linear divisor. Summing over the $O(h)$ choices per height costs
$O(H^{n-1}\log^2(2H))$. A cofactor with full symmetric group on at
least two roots is irreducible and has no rational root.
\end{proof}

\subsection{Normalizing cubics and quartics}\label{low}
For $n=3,4$ work first with separable forms of content one and
height between $H/2$ and $H$. Denote the first two coefficients
by $a,b$. For any fixed $\eta>0$, after one of boundedly many
substitutions $Z\mapsto Z+tX$ we have
\begin{equation}\label{a4-normal}
 |a|\asymp_\eta H,\qquad (a,b)\ll_\eta H^\eta,\qquad \Hgt(f)\ll_\eta H.
\end{equation}
Indeed the new first two coefficients are
$g(t),g'(t)$, where $g(T)=F(1,T)$ for the original form.
This polynomial is separable of degree $n$ or $n-1$. Take $1\le t\le M$, where $M>4+28/\eta$
is fixed. Interpolation shows that at most four $|g(t)|$ can be
less than $c_M H$ for sufficiently small $c_M>0$. Each gcd divides
the nonzero resultant of $g,g'$, of size $O(H^7)$. For a prime $p$,
the fifth largest valuation of $g(t)$ is at most
$10\log_p M$ by Vandermonde inversion at five such arguments
and primitivity, and is zero for $p>M$. The top four valuations
of the gcds at each prime are bounded by the valuation of the
resultant. Thus the product of the gcds is $\ll_M H^{28}$. Among the
$M-4$ or more arguments with $|g(t)|\gg_M H$, at least one gcd is
$\ll_M H^{28/(M-4)}$, as claimed.

In particular if $a$ and $b^2\bmod |a|$ are given, there are
$O_\eta(H^{\eta+o(1)})$ choices for $b$. At $p^l\Vert a$ a square
with root $b$ has at most $4p^{\min(l,v_p(b))}$ roots, by removing
the common $p$-power before counting unit roots. Multiply over $p$,
using \eqref{a4-normal}. If only $3b^2\bmod |a|$ is given, there are at most three possible
classes for $b^2$, so the bound is unchanged.

We also use the uniform estimate
\begin{equation}\label{normeq}
 \#\{(x,y)\in\Z^2:x^2+27s y^2=M,\ |x|,|y|\le H^{O(1)}\}
 \ll H^{o(1)}
\end{equation}
for nonzero integers $s,M$ of size $H^{O(1)}$. Factor over $\Z$
if $-3s$ is a square. Otherwise $(x+3y\sqrt{-3s})$ divides $(M)$ in a
quadratic field, leaving $H^{o(1)}$ ideals. The two conjugate moduli
are between $H^{-O(1)}$ and $H^{O(1)}$, so each ideal has $O(\log H)$
possible generators. This is uniform since a real quadratic unit
of modulus greater than one has modulus at least $(1+\sqrt5)/2$.

\subsection{Cubics}
Write $\Delta=sy^2\ne0$ with $s$ squarefree. An odd tame index
can only be one. Thus $R_3=r$ leaves at most eight choices $s=tr$
with $t$ supported on $2,3$, allowing both signs. For
$f=aX^3+bX^2+cX+d$ put
\[
 I=b^2-3ac,\qquad J=2b^3-9abc+27a^2d,\qquad
 4I^3=J^2+27s(ay)^2 .
\]
If $I=0$, the equation $3ac=b^2$ costs $H^{2+o(1)}$ including $d$,
by the divisor bound for $b\ne0$ and directly for $b=0$.
Each $0<|I|\ll H^2$ leaves $H^{o(1)}$ choices for $J,ay$ by
\eqref{normeq}, hence also for $a$ since $ay\ne0$. Now $b^2\equiv I
\bmod |a|$, and $a,b,I,J$ recover $c,d$. Taking $\eta$ arbitrarily
small and summing shells and contents proves the cubic line of
\eqref{rambound}. For comparison with the monic case see
\cite{Lefton,CD} and \cite[Theorem~1.7]{WX}.
The only proper transitive subgroup in degree three is $A_3$,
so taking $r=1$ gives the required upper bound for $U_3(H)$.
For the lower bound use the homogeneous version of Shanks' family \cite{Shanks},
\[
 aX^3-bX^2-(b+3a)X-a,\qquad 1\le a,b\le H/5,
\]
where $a$ is odd and $b$ is even. Each member is irreducible modulo two and has
discriminant $(b^2+3ab+9a^2)^2$. This gives $\gg H^2$ examples.

\subsection{Quartic resolvents}
A separable quartic with a rational projective root has the same
$R_4$ as the $R_3$ of its cubic cofactor. Summing the cubic bound over
primitive linear factors of height $h\ll H$, including $Z$, costs
$O_\eps(H^{2+\eps})$. By \eqref{reducible} and \eqref{impbound}, for
the quartic estimate in \eqref{rambound} it remains to treat
the groups $S_4,A_4$. These are precisely the transitive groups
of degree four acting transitively on the three pairings.

For $f=aX^4+bX^3+cX^2+dX+e$ use the invariants
\[
 I=c^2-3bd+12ae,\quad J=72ace+9bcd-27ad^2-27eb^2-2c^3,\quad
 4I^3-J^2=27\Delta.
\]
If $I=0$, fix $b,c,d$ and factor $12ae=3bd-c^2\ne0$, at cost
$H^{3+o(1)}$. This case cannot occur for $A_4$, where $\Delta$ is
a nonzero square. Otherwise $R_4=r$ gives, by \eqref{inertia},
\[
 \Delta=sY^2,\quad s=trC,\quad t\in\{\pm1,\pm2,\pm3,\pm6\},
 \qquad C=\prod_{p>4,\ j_p=3}p .
\]
At $p\mid C$ the reduction is a scalar times a fourth power, so
$p\mid I$. Each $0<|I|\ll H^2$ therefore gives $H^{o(1)}$ choices for
$s$, and then for $J$ by \eqref{normeq}.

We use the classical cubic invariant of a binary quartic in the
normalization of Cremona and Fisher \cite[\S\S1--2]{CF}. For a
pairing of the roots $\alpha_i$ put
\[
 \nu=a(\alpha_i\alpha_j+\alpha_k\alpha_l),\quad
 \varphi=3\nu-c,\qquad P(T)=T^3-3IT+J.
\]
The three values of $\nu$ are roots of the monic integral polynomial
$T^3-cT^2+(bd-4ae)T+4ace-ad^2-b^2e$ by expansion. Hence the values
of $\varphi$ are roots of $P$, with $\disc P=27(4I^3-J^2)=27^2\Delta$.
The three roots are distinct and permuted transitively, so $P$ is irreducible. Set $K=\Q(\varphi)$ and for any field
$M$ put $d_M=\sqrt{|\disc M|}$ and $h_2(M)=|\mathrm{Cl}(M)[2]|$.
Write
\[
 x=3b^2-8ac,\qquad y=b^3-4abc+8a^2d,\qquad
 z=(x+4a\varphi)/3=b^2+4a(\nu-c)\in\OO_K .
\]
The pair-sum identity and norm relation are
\[
 z=a^2(\alpha_i+\alpha_j-\alpha_k-\alpha_l)^2,\qquad
 27N_{K/\Q}z=x^3-48Ia^2x-64Ja^3=27y^2\ne0.
\]
Indeed the first follows by expanding the square, and the second
by multiplying over the three pairings and using the elementary
symmetric functions. Nonvanishing follows from $\varphi\notin\Q$.
Factor $(z)=\mathfrak r\mathfrak b^2$ with $\mathfrak r$ squarefree.
For fixed $I,J$ there are $H^{o(1)}$ choices of $\mathfrak r$.
Indeed at $p\nmid6\disc(P)\Delta$ the splitting field of $P$
is unramified. At a prime above $p$ at most one conjugate of $z$
can vanish modulo the prime if $p\nmid a$, so its valuation is
even by the norm identity. If $p\mid a$ then $p\nmid b$ by
separability at infinity, and $p\nmid x$. This proves the claim
by the divisor bound.

\begin{lemma}\label{conic}
For fixed $I\ne0,J,\mathfrak r$, the number of quartics satisfying
\eqref{a4-normal} with Galois group $S_4$ or $A_4$ and these data is
\[
 \ll_\eta H^{2\eta+o(1)}h_2(K)(1+H D^{-1/3}),
 \qquad D=d_K\sqrt{N\mathfrak r},
\]
where $N$ denotes ideal norm.
\end{lemma}
\begin{proof}
Since $[\mathfrak b]^2=[\mathfrak r]^{-1}$, there are at most
$h_2(K)$ choices for $[\mathfrak b]$.
Choose a representative $\mathfrak b_0$ and a generator $u$ of
$\mathfrak r\mathfrak b_0^2$ up to unit squares, with at most
eight choices by the unit theorem. We can write
\[
 z=u\beta^2,\quad \beta\in\mathfrak b_0^{-1},\qquad
 \ell(u\beta^2)=0,
\]
where $\ell:K\to\Q$ extracts the $\varphi^2$-coordinate in the
power basis. The $\varphi^2$-coordinate pairing $(v,w)\mapsto
\ell(uvw)$ is nondegenerate, since $u\ne0$ and $K$ is a field.
The vectors $(\sqrt{|\sigma u|}\,\sigma\beta)_\sigma$ thus lie on
a nonsingular real projective conic after passage to directions.
They have length $O(H)$ since each conjugate of $\varphi$ is
$O(H)$ by the equation $P(\varphi)=0$. The lattice of these vectors
before imposing the conic has determinant $2^{-r_2}D$, since
$|N_{K/\Q}u|=N\mathfrak r\,(N\mathfrak b_0)^2$. At each of the
$r_2$ complex places use real and imaginary coordinates, both
scaled by $\sqrt{|\sigma u|}$.

The number of projective directions on any nonsingular conic
represented by vectors of a three-dimensional lattice of determinant
$\asymp D$ and length at most $R$ is $O(1+R/D^{1/3})$. Normalize a largest
coordinate to one. In each of the three squares $[-1,1]^2$ cut the conic
into $O(1)$ arcs which, after interchanging coordinates if necessary,
are graphs with monotone slope of absolute value at most one.
Indeed one may cut at the boundary, vertical and horizontal tangencies
and slopes $\pm1$ by B\'ezout, and a nonsingular conic has no flex.
Subdivide whenever the abscissa or slope crosses a multiple of
$s=c\min(1,D^{1/3}/R)$. There are $O(1/s)$ pieces. On one piece
the graph stays within $s^2$ vertically of a tangent over length
at most $s$. Three original vectors would have determinant
$O(R^3s^3)$, smaller than the lattice determinant for small $c$,
hence be dependent.
A line contains at most two points of the conic, proving the claim.

Write a vector as $k$ times a primitive lattice vector, $k>0$.
Then $z/k^2\in\OO_K$ by the ideal identity for $u$. Hence $k^2\mid x$
by the trace. Put $g=(k^2,4a)$ and $l=k^2/g$. We have
$g\le4(a,x)=4(a,3b^2)\ll H^{2\eta}$ and
\[
 (4a/g)(\varphi/l)=3z/k^2-\operatorname{Tr}(z/k^2)\in\OO_K .
\]
As $(4a/g,l)=1$, $\varphi/l$ is integral, so $l^2\mid3I$ by its
second elementary symmetric function. For each of the $H^{o(1)}$
possible $l$, the condition $l\mid k^2$ makes $k$ a multiple of
$\prod_{p\mid l}p^{\lceil v_p(l)/2\rceil}\ge\sqrt l$, while
$k\ll H^\eta\sqrt l$. This costs $O(H^{\eta+o(1)})$ per direction.
Finally $z$ determines $x,a$ and $y$ up to sign. Since
$3b^2\equiv x\bmod |a|$, \eqref{a4-normal} gives $O_\eta(H^{\eta+o(1)})$
choices for $b$, and $x,y,I$ determine $c,d,e$ in succession.
\end{proof}

Now $d_K\le\sqrt{|\disc P|}\ll H^3$, and
$h_2(K)\ll d_K^{.56}$ by \cite[Theorem~1.1 and the following paragraph]{BST}.
Summing Lemma~\ref{conic} over $I,J,\mathfrak r$ costs at most
\[
 \ll_\eta H^{2+2\eta+o(1)}
       \max_{1\le d\ll H^3}d^{.56}(1+Hd^{-1/3})
 \ll_\eta H^{3.68+2\eta+o(1)}.
\]
This proves the quartic line of \eqref{rambound} after summing shells
and contents and taking $\eta<\eps/2$.

\subsection{The alternating group and an index in the root field}
Suppose the group is $A_4$, and write $L=\Q(\alpha)$ for a root
field. Then $K$ is cyclic cubic and $d_K,d_L$ are integers.
We shall use
\begin{equation}\label{fields}
 \#\{L:d_L\le T\}\ll T\log(2T),\qquad
 \sum_{K:\ d_K\le T} h_2(K)\ll T,
\end{equation}
over $A_4$-quartic and cyclic cubic fields respectively, by
\cite[Theorems~1.1 and~1.5]{WX}. Two divisibility properties
make these estimates useful here. First,
\begin{equation}\label{a4-volume}
 d_K\mid C_0 I,\qquad d_L\ll D
\end{equation}
for an absolute positive integer $C_0$. Indeed each ramified $p>3$
in $K$ is totally ramified and occurs once in $d_K$. The three
conjugates of $\varphi$ agree modulo the prime above $p$, hence are
zero there by trace zero. This gives $p\mid I$. The normal closure
of $L$ is generated over $K$ by square roots of the three conjugates
of $z$, since the pair-sum differences and the total sum recover all
the roots. Thus $p>3$ ramified in $L$ but unramified in $K$ divides
$N\mathfrak r$, as square roots of elements of even valuation give
unramified extensions in odd residue characteristic. The latter norm
is a square. Each ramified $p>3$ occurs once in $d_L$ since every
nonidentity element of $A_4$ has index two. Here and below the
exponents at $2,3$ are bounded by the local different bound
\cite[Ch.~III, \S6]{Serre}.

Let $\mathfrak d=\{z\in\OO_L:z\alpha\in\OO_L\}$. We have
$N\mathfrak d=|a|$ by primitivity and the nonarchimedean Gauss norm
in $f=a\prod_\sigma(X-\sigma\alpha)$. Indeed at a prime of ramification
degree $e'$ and residue degree $f'$ the $e'f'$ embeddings there
each contribute $p^{v_{\mathfrak p}(\mathfrak d)/e'}$ to the product of
the linear-factor norms. Define
\[
 \Lambda=\mathfrak d^{-1},\qquad W=\Q+\Q\alpha,\qquad
 b_\alpha=[\Lambda\cap W:\Z+\Z\alpha].
\]
The second divisibility property is
\begin{equation}\label{index4}
                         b_\alpha^4\mid I.
\end{equation}
In fact, for a basis $u,v$ of $\Lambda\cap W$, the binary quartic
$G(U,V)=a N_{L/\Q}(uU+vV)$ is integral. Each product in a coefficient
of the norm lies in $\prod_\sigma\sigma(\mathfrak d^{-1})$ after
extension to the normal closure. As $\sigma$ runs over all embeddings
of $L$, this product is precisely the extension of the ideal norm,
namely $(N\mathfrak d)^{-1}\OO_{L^{\rm gal}}$.
Now $F=aN_{L/\Q}(X-\alpha Z)=G\circ M$ for an integral matrix
with $|\det M|=b_\alpha$. The identity $I(G\circ M)=(\det M)^4I(G)$
follows directly on diagonal matrices, shears and interchange of
variables. This proves \eqref{index4}. 

Since $N\mathfrak r\le y^2\ll H^6$ and $d_K\ll H^3$, we have
$d_L\ll D\ll H^6$. Fix one of the $O(\log H)$ dyadic ranges $d_L\asymp T$ and put $B=\max(1,H^{3/2}/T)$.
If $b_\alpha\ge B$, for fixed $K$ and $b_\alpha=l$ there are
$O(H^2/(l^3d_K))$ possible $I$. Indeed $I\ne0$ is divisible by both
$l^4$ and $d_K/(d_K,C_0)$, whose gcd is $O(l)$ by tame ramification.
Here $\Delta$ is a square, so each $I$ leaves only $H^{o(1)}$ pairs
$J,\mathfrak r$ by the preceding argument.
By \eqref{a4-volume}, Lemma~\ref{conic} and partial summation in
\eqref{fields}, this range contributes
\begin{align*}
 &\ll_\eta H^{2+2\eta+o(1)}(1+HT^{-1/3})
 \sum_{l\ge B}l^{-3}\sum_{d_K\ll H^2}\frac{h_2(K)}{d_K}\\
 &\ll_\eta H^{2+2\eta+o(1)}B^{-2}(1+HT^{-1/3})
 \ll_\eta H^{5/2+2\eta+o(1)}.
\end{align*}

If $b_\alpha<B$ then $T<H^{3/2}$. Fix $L$ and $\mathfrak d$.
All conjugates of $\alpha$ are bounded by \eqref{a4-normal}.
In the Minkowski space of $L$ take a fixed ball containing $1$ and
all possible $\alpha$. Its lattice points in $\Lambda$ span a space
of rank at least two when a root occurs. In rank two the span over
$\Q$ is necessarily $W$. Take a basis $u,v$ of $\Lambda\cap W$
with $1=t u$, $t\in\Z_{>0}$. Write $\alpha=i u+jv$. Then
$0<t|j|=b_\alpha<B$, so there are $O(B/t)$ choices of $j$ and
$O(t)$ choices of $i$ for each $j$, by boundedness.

In rank four the count is $O(H/T)$ by $\det\Lambda\asymp T/H$.
In rank three it is $O(H^{3/4}T^{-1/2})$. Indeed, if $\lambda_i$ are
the Euclidean successive minima, three independent shortest vectors
give a nonzero dual vector by taking their determinant against the
last variable and dividing by $\det\Lambda$. Thus
\[
 \lambda_1\lambda_2\lambda_3
 \gg \det(\Lambda)\lambda_1(\Lambda^\vee)
 \gg (T/H)(H/T^2)^{1/4}.
\]
For the last inequality use the trace-dual ideal
$\mathfrak d\mathfrak D_L^{-1}$, with $\mathfrak D_L$ the different,
whose nonzero elements have absolute norm at least $|a|/d_L^2$.
The trace and Euclidean pairings differ by conjugation and fixed
coordinate factors. We use the elementary lattice point bound
recalled in Section~\ref{pencils}.

Each $\alpha$ determines its primitive polynomial up to sign.
There are at most $H^{1+o(1)}$ possible denominator ideals per field by prime ideal
factorization. The first estimate of \eqref{fields} now bounds the count by
\[
 O\big(H^{o(1)}(HTB+H^{7/4}T^{1/2}+H^2)\big)=O(H^{5/2+o(1)}).
\]
Summing and taking $\eta$ sufficiently small proves the $A_4$
bound of Theorem~\ref{thm:low}. Together with \eqref{imp} and the
reducible counts in Section~\ref{prelims} this proves the theorem.

\section{Quintics and lattices of repeated roots}\label{mark}

In this section and the next let $n=5$ and write
$F=aX^5+bX^4Z+cX^3Z^2+dX^2Z^3+eXZ^4+fZ^5$.
We prove the following form of the quintic estimate.
\begin{proposition}\label{quinticprim}
There are $O(H^{5-1/3000})$ irreducible integral binary quintics
$F$ of content one with $\|F\|\le H$ and $R_5(F)\le H^{1/2000}$.
\end{proposition}

Throughout Sections~\ref{mark} and~\ref{recover}, we may discard
sets of $O(H^{5-1/3000})$ forms. All decimals
denote exact rational numbers. We shall use
\[
 \kappa=.0005,\quad\eta=2\kappa=.001,\quad
 \sigma=.0016,\quad\lambda=.002,\quad\beta=.13.
\]
The argument has two stages. First we find a prime $p>H^{1-\sigma}$
with $j_p=2$ and use the lattice attached to its multiple roots to
show that in fact $p>H^{1.56}$. This prime supplies a congruence
on each of several auxiliary planes. We then use these congruences
to control the other primes dividing the discriminant. We complete
the proof of Proposition~\ref{quinticprim} in Section~\ref{recover}.

\subsection{The discriminant squareclass}
\begin{lemma}\label{smallclass}
For all but $O(H^{5-1/3000})$ of the forms in Proposition~\ref{quinticprim},
the signed squarefree part $s$ of $\Delta(F)$ and the absolute
discriminant $D_K$ of a root field $K$ satisfy
\begin{equation}\label{rad}
 0<|s|\le30 H^\eta,\qquad
 C_2:=\prod_{\substack{p>5\\v_p(D_K)=2}}p > H^{.70}.
\end{equation}
\end{lemma}
\begin{proof}
We may assume $D_K>H^{2.01}$. Bhargava's quintic field count
\cite[Theorem~1]{Bh5} and \eqref{fieldcount} give
$O(H^{4.01+o(1)})$ forms below this threshold. Here $D_F=D_K$.
For $p\le5$ we have $v_p(D_K)=O(1)$ by the local different bound.
Put
\[
 C=\prod_{p>n,\ j_p\ge3}p,\qquad
 W=\prod_{p>n,\ j_p\ge2}p^{j_p-1}.
\]
Since
$2(j-1)\ge j+\mathbf1_{j\ge3}$ for $j\ge2$, if $C>H^\kappa$ then
\[
 W\gg (D_K C/R_5(F))^{1/2}\gg H^{1.005}>X_0:=H^{1+\kappa}
\]
for sufficiently large $H$.
Order the primes in $W$ by decreasing $j_p$ and stop as soon as
the partial weight reaches $X_0$. Let $D$ be the unweighted product
before this step and $W_0$ its weight. The crossing prime has
$j_p=j$ and satisfies $p\ge Y=(X_0/W_0)^{1/(j-1)}$.
If $j\ge3$ then $W_0\ge D^{j-1}$ and $DY\le X_0^{1/(j-1)}$.
If $j=2$ all primes of $C$ have already occurred, so $W_0\ge DC$
and $DY\le X_0/C$. In either case $DY\le H$. Fix $D$, the indices at its prime
divisors and the crossing index $j$. At most
$H^{o(1)}D^{n+1}/(DW_0)$ classes occur modulo $D$, by the
codimensions of the cones above. Applying Lemma~\ref{ek} gives
\[
 \ll H^{n+1+o(1)}/(DW_0Y^{j-1})=H^{n+1+o(1)}/(D X_0)
\]
for this assignment. The bound is now independent of the indices.
There are $H^{o(1)}$ assignments for each $D$ and summing over
$D\le H$ saves $\kappa-o(1)>1/3000$ for large $H$.

We are left with $C\le H^\kappa$. By \eqref{inertia} we have
$|s|\le30 C R_5(F)\le30H^\eta$. Also
$D_K\ll C_2^2 C^4 R_5(F)$, proving \eqref{rad}.
\end{proof}

For the forms left by Lemma~\ref{smallclass} put
\begin{equation}\label{square}
 0<|s|\le30H^\eta,\qquad
 Y=\sqrt{s\Delta(F)}\in\Z_{>0},\qquad Y\ll H^{4+\eta/2}.
\end{equation}
The last bound follows from homogeneity of degree eight.

\subsection{Marking repeated roots}
Write $V_i$ for the space of binary forms of degree $i$ over the
field in question. At a prime $p>5$ we call either of the following
a \emph{strong mark} on $F$.
\begin{itemize}
\item[\textup{T.}] A projective linear form $L$ over $\F_p$ with
$F\bmod p\in L^3V_2$.
\item[\textup{D.}] A projective quadratic $G$ over $\F_p$ with
$F\bmod p\in G^2V_1$.
\end{itemize}
We allow $G$ to have a repeated root. A nonzero reduction has
$O(1)$ marks and admits a mark exactly when $i_p(F)\ge2$. In
degree five a triple root is rational over $\F_p$, and two
distinct double roots form a Frobenius-stable pair.

\begin{lemma}\label{lem:large-mark}
For all but $O(H^{5-1/3000})$ of the forms in
Proposition~\ref{quinticprim}, some prime dividing
$C_2$ exceeds $H^{1-\sigma}$.
\end{lemma}
\begin{proof}
We combine the square sieve \cite{HB} for \eqref{square} with the
Fourier transform of the mark count. Let $W_p$ be the sum of the indicators
of the above subspaces, also at the origin, and put
$\psi_p(F)=(\frac{\Delta(F)}p)$, with the character zero at zero.
Normalize Fourier transforms on $\F_p^6$ by $p^{-6}$. Then
\begin{equation}\label{four}
 \widehat\psi_p(0)=0,\quad
 \sum_m|\widehat\psi_p(m)|^2\le1,\quad
 \widehat W_p(0)\ll p^{-2},\quad
 |\widehat W_p(m)|\ll p^{-3}\quad(m\ne0).
\end{equation}
Indeed on a squarefree divisor of degree five on $\PP^1$ the
character is the sign of Frobenius on the roots, by the alternating
product of the pairwise determinants of the linear factors.
It equals minus the divisor M\"obius function and is independent of
scalar. The generating function of the M\"obius sums is
$(1-z)(1-pz)$, the reciprocal of the zeta function of $\PP^1$.
This proves the first identity, and the second bound is Parseval.
A subspace of codimension $c$ contributes $p^{-c}$ on its
annihilator and zero elsewhere. Here $c$ is three or four.
A nonzero functional annihilates $O(1)$ spaces $L^3V_2$ and $O(p)$
spaces $G^2V_1$. Indeed at least one equation in the coefficients
of $L$ or $G$, respectively, is nontrivial since cubes of linear
forms span $V_3$ and squares of quadratics span $V_4$.

Suppose every prime of $C_2$ is at most $H^{1-\sigma}$. If one
exceeds $H^{.54}$, take such a prime for $r$. Otherwise multiply
primes of $C_2$ in any order until the product $r$ first reaches
$H^{.70}$, using \eqref{rad}. Then $r\le H^{1.24}$.
In every case $r\mid C_2$ and $W_r(F)=\prod_{p\mid r}W_p(F)\ge1$.

Work in dyadic ranges $r\asymp R$, truncated at any endpoints
specified below. Majorize the box by a fixed nonnegative smooth
compactly supported weight $w(F/H)$ and divide all sums by $H^6$.
For a periodic weight of modulus $q$ used below, Poisson summation
then gives a sum of normalized Fourier coefficients multiplied by
$\widehat w(Hm/q)$, up to a sign of the frequency. We may truncate
at $\|m\|\le H^\sigma q/H$ with error smaller than any fixed power
of $H^{-1}$, by rapid decay and the polynomial bounds on the moduli
and weights. The Chinese remainder theorem and \eqref{four} give
\[
 |\widehat W_r(m)|\ll H^{o(1)}R^{-3}\gcd(r,m_1,\ldots,m_6).
\]
The sum of this gcd over $0<\|m\|\le J$ is $O(J^6)$, by summing
$u(J/u)^6$ over divisors $u\mid r$, $u\le J$.

For $H^{1+\sigma}\le r\le H^{1.24}$ take $q=r$ and
$J\asymp H^\sigma R/H$. The total for the range is
\[
 \ll H^{o(1)}(R^{-1}+R^{-2}J^6)
 \ll H^{-1-\sigma+o(1)}.
\]
For $r\le H^{1+\sigma}$ put $P=H^{1+3\sigma}/R$ and fix $s$
as in \eqref{square}. Average $(\frac{s}{\ell})\psi_\ell(F)$ over
primes $\ell\in[P,2P]$ coprime to $rs$. There are
$\gg P/\log P$ such primes since $P\gg H^{2\sigma}$. On the forms
in \eqref{square} the square of this average is at least $1/4$,
since only $O_\sigma(1)$ such primes can divide $s\Delta(F)$.
Multiply by $W_r$ and the smooth weight. Completion for $W_r$
alone gives $\ll H^{o(1)}R^{-2}$ per $r$. Indeed, the nonzero
frequencies cost $\ll H^{o(1)}R^{-3}(H^\sigma R/H)^6$, and
$R^5 H^{6\sigma-6}\ll H^{-1+11\sigma}$. Thus the diagonal contributes
$\ll H^{o(1)}(RP)^{-1}=H^{-1-3\sigma+o(1)}$ in total.

For $\ell\ne\ell'$ use $q=r\ell\ell'$ and
\[
 J\asymp H^\sigma RP^2/H=H^{1+7\sigma}/R .
\]
The zero term vanishes. For each character transform the argument
is an invertible scalar multiple of $m$ modulo its prime. Hence
by Cauchy--Schwarz and \eqref{four} the sum of the products of their
absolute values for $\|m\|\le J$ is $O((1+J/P)^6)=O(H^{24\sigma})$.
For the prime choice $r>H^{.54}$ one has $J<r$, so the gcd is one
at nonzero frequencies. In the other cases $R\gg H^{.70}$ and
the gcd is at most $J$. Thus the off-diagonal total is
\[
 \ll H^{24\sigma+o(1)}R^{-2}
 \begin{cases}
 1&\text{for the prime choice},\\
 J&\text{otherwise}.
 \end{cases}
\]
Both bounds are $\ll H^{-1.04}$ for large $H$. Summing over
$O(H^\eta)$ values of $s$ and the dyadic ranges proves the lemma.
\end{proof}

\subsection{Plane sections of the discriminant}
Two independent short lattice vectors give a grid on which we can
sieve for square values. A plane of perturbations $(uX+vZ)w$ has
an additional property that will be useful for elimination.

\begin{lemma}\label{lem:pencils}
Let $F$ be an irreducible rational binary quintic and $P,Q$ rational
quintics independent modulo $\Q F$. The polynomial
$\Delta(F+uP+vQ)$ is not a square in $\C[u,v]$. If $P=Xw,Q=Zw$
for a nonzero quartic $w$, only boundedly many $(u,v)$ over $\C$
give a triple root or two double roots.
\end{lemma}
\begin{proof}
The three forms have no common geometric root by irreducibility.
The image of $r=[F:P:Q]$ is a nonlinear plane curve. Its degree
times the degree of the parametrization is five, so $r$ is
birational. In a local coordinate the Wronskian $\det(r,r',r'')$
is generically nonzero by linear independence. At an immersive
point the unique member with a multiple root there has coefficients
$\tau=[r\times r']$. This defines, after cancellation, a morphism of
degree at most eight. Its tangent at a general point has equation $c\cdot r=0$,
since $r\times r'$ and $r\times r''$ are independent. Thus it recovers
$r$ and $\tau$ is birational onto a nonlinear curve.

A general point of this dual curve corresponds to a single ordinary
double root. Indeed remove the images of the Wronskian zeros, the
singular points of the curve and its intersections with the lines
$c\cdot r(y)=0$ for nonimmersive points $y$. These sets have bounded
size by the degree bounds and B\'ezout. Over the remaining smooth
locus the normalization is one-to-one. We can take the coefficient
of $F$ to be one and the double root away from the zeros of $F$.
At least one of $P,Q$ is then nonzero at the root. Vary its
coefficient by $t$ and write the local quadratic factor in a
coordinate centered at the root as $x^2+A(t)x+B(t)$.
Then $A(0)=B(0)=0$ and $B'(0)\ne0$, since the remaining factor
is a unit there. Thus $A^2-4B$, and hence the discriminant, has a
simple zero. In the special plane all roots
of a finite member lie where $w\ne0$, so $[P:Q]=[X:Z]$ makes $r$
immersive at every such root. The finite exceptional set already
described therefore contains all the required pairs.
\end{proof}

\subsection{The lattice of a strong mark}\label{pencils}
Set
\[
 c_0=.04,\qquad \alpha=.03,\qquad
 H_0=H^{1-c_0},\qquad K_0=H^{1-\alpha}.
\]
A strong mark defines a full lattice $\Lambda$ of integral
quintics. We use sup-norm minima for boxes. The analogous estimate
for Euclidean balls follows by equivalence of norms. For a lattice
in fixed dimension with successive minima
$\lambda_i$, the number of points of any coset in a box of side
$2T$ is $\ll\prod_i(1+T/\lambda_i)$. Indeed use a basis adapted
to the saturated flag of independent shortest vectors, and reduce
coordinate $i$ modulo the least power of two strictly greater than
$2T/\lambda_i$, allowing one. If two points agree, divide their
difference by the modulus of its last nonzero coordinate $j$.
All earlier moduli are multiples of this one, giving a lattice vector
outside the preceding span of norm $<\lambda_j$.

\begin{lemma}\label{short}
For all but $O(H^{5-1/3000})$ of the forms in Proposition~\ref{quinticprim},
every strong mark with $p>H^{1-\sigma}$ has $\lambda_1>H_0$.
\end{lemma}
\begin{proof}
The total number of incidences of separable forms in the doubled
box with such marks, counting only nonzero reductions, is
$\ll H^{5+\sigma+o(1)}$ by Lemma~\ref{ek} with $j=2$. Each nonzero
discriminant has boundedly many prime divisors of these sizes,
and the number of marks per nonzero reduction is bounded.

\smallskip\noindent
\emph{Sieving on a grid.}
For each mark choose once and for all a basis for the rational span
of the lattice vectors of size at most $K_0$, from among these
vectors. When two such basis vectors $P,Q$ are independent
modulo $\Q F$, partition each coset of $\Z P+\Z Q$ in the lattice
into square blocks of side $M=\lfloor H^{\alpha/2}\rfloor$ in these
coordinates. A block meeting the original box lies in the doubled
box. In a block containing such an $F$, the polynomial
$s\Delta(F+uP+vQ)$ is geometrically nonsquare by Lemma~\ref{lem:pencils}.
Its degree is bounded and its coefficients are of size $H^{O(1)}$.

For fixed $s$ at most $O(M^{2-1/5})$ points in this block give nonzero
square values. Indeed sieve with primes of size $M^{1/4}$. All but
$O(1)$ preserve geometric nonsquareness. To see this, the squares of
polynomials of degree at most four form a closed cone by projectivity,
and a fixed integral defining equation nonzero on our polynomial has
value of size $H^{O(1)}$. The quadratic character has complete mean
$O(\ell^{-1/2})$ at a good prime $\ell$ by Lang--Weil applied to the
geometrically integral double cover \cite{LW}. Each nonzero square
value is detected by a mean of at least $1/2$ for large $H$. Sum the
square of this mean. The diagonal costs $O(M^{7/4}\log M)$. For two
distinct primes, completing both intervals modulo their product
gives $O(M^{7/4}+M^{3/2})$, including boundary strips.

Each such block supplies $\gg M^2$ separable incidences, by the grid
bound for the discriminant. Here we count all separable points,
without the square condition. At most one point reduces to zero since
the differences have size $O(MK_0)<p$ for the marked prime $p$.
Thus summing over marks, the bounded list of basis pairs and $s$ costs
\[
 \ll H^{5+\sigma+\eta+o(1)}M^{-1/5},
\]
saving $\alpha/10-\sigma-\eta$ before subpower losses. This covers
spans of dimension at least three, and planes not containing $F$.

If the span has dimension two and contains $F$, it contributes
$O(H^2/(\lambda_1\lambda_2))$ points. It also contains
$\gg K_0^2/(\lambda_1\lambda_2)$ separable lattice vectors of
size $O(K_0)$, by taking a grid on two successive shortest vectors
with side lengths large constant multiples of $K_0/\lambda_i$.
The discriminant is nonzero on the span as a polynomial. On a grid
of side lengths $M_1,M_2$ its zeros occupy a proportion
$O(1/\min_i M_i)$ by univariate root counting in succession. None of these
vectors reduces to zero. Lemma~\ref{ek} at scale $O(K_0)$ with
threshold $K_0$ bounds the total number of these incidences by
$\ll H^{o(1)}K_0^5$, since $p/K_0\to\infty$. Comparing counts
gives $\ll H^{2+o(1)}K_0^3$ forms.

\smallskip\noindent\emph{One direction.}
Suppose $\lambda_1\le H_0$ and the vectors up to $K_0$ are collinear.
A shortest vector $v$ has content one since $\|v\|<p$. Write
$v=\pm\prod_i f_i^{e_i}$ with the $f_i$ distinct, nonassociate
primitive irreducibles. Suppose they remain separable and pairwise
coprime at $p$. A root of multiplicity at least three then comes
from a rational linear factor. A T mark is supplied by its cube,
and a D mark supported at a single root by its fourth power.
For a D mark with two distinct roots, the product of the $f_i$
with $e_i\ge2$ has degree two, so its square supplies the mark.
In each case we have a divisor of $v$ of degree at most four.
By \eqref{mult} multiplying it up to degree five by two monomials gives
independent lattice vectors of size $O(H_0)<K_0$, a contradiction.

Hence $p$ divides a nonzero product of discriminants and pairwise
resultants of size $H^{O(1)}$, so each $v$ allows boundedly many
primes and marks. For $\|v\|\asymp T$ there are
$\ll H^{o(1)}T^5$ possibilities for $v$, by Lemma~\ref{ek} at
threshold $T$ or by the discriminant hypersurface if $v$ is
inseparable. In any cube of side $K_0/2$ the lattice differences are
collinear, so there are $O(K_0/T)$ points. Summing gives
\[
 \ll H^{o(1)}(H/K_0)^6 K_0 H_0^4
   =H^{5+5\alpha-4c_0+o(1)}.
\]
This completes the proof.
\end{proof}

Call a prime carrying a strong mark with $p>H^{1-\sigma}$ a
\emph{witness}. Lemma~\ref{lem:large-mark} provides one dividing
$C_2$. By Lemma~\ref{short} each mark accounts for $O(H^{6c_0})$
forms by packing. The number of possible marks for primes up to $P$
is $O(P^2)$ for T and $O(P^3)$ for D. Since
$2(2.36)+6c_0<5$ and $3(1.56)+6c_0<5$, we may impose the
following restrictions on every witness, using also Lemma~\ref{ek}
to remove $i_p\ge3$ for $p>H$ at cost $\ll H^{4+o(1)}$.
\begin{equation}\label{gap}
 i_p=2,\qquad p>H^{2.36}\ \text{for T},\qquad
 p>H^{1.56}\ \text{for D}.
\end{equation}
Every witness divides $\Delta(F)$ and hence $Y$. We call the
forms left at each stage of the proof the \emph{remaining forms}.

\subsection{Elimination on a plane}\label{planeelim}
Consider only the forms in Proposition~\ref{quinticprim} remaining
after \eqref{gap}. Every such form has a witness.

\begin{lemma}\label{inputline}
Let $w$ be a nonzero integral quartic of size $O(H^{.95})$.
In any square of side $1\le T\ll H/\|w\|$ in the integer
parameters of $F+(uX+vZ)w$ there are $O(T)$ remaining forms.
Thus for any subset $\mathcal A$ of integral quintics stable under
addition and subtraction of $Xw,Zw$,
\[
 \#\{\text{remaining forms in }\mathcal A\}\ll
 \frac{\|w\|}{H}\,\#\{G\in\mathcal A:\|G\|\le2H\}.
\]
\end{lemma}
\begin{proof}
Take a remaining form as origin. The locus of at most three distinct
roots, including the zero form, is cut out by the order-seven minors
of the Sylvester matrix of the two quartic partial derivatives.
Indeed the degree of their gcd is the sum of the multiplicity
excesses in characteristic zero and in characteristic $>5$.
By Lemma~\ref{lem:pencils} the common zero set on our plane is finite
in characteristic zero. Elimination gives a nonzero $E(u)\in\Z[u]$
in the ideal of the minors, of bounded degree and height $H^{O(1)}$.
For instance, over $\Q(u)$ the minors in $v$ have gcd one. Solve
the B\'ezout identity in bounded degree by minors of the coefficient
matrix and clear denominators. This uses the elimination principle
of the double discriminant method \cite{Bh}.

The boundedly many zeros of $E$ cost $O(T)$ points. For every other
integer $u$ occurring at a remaining form, each of its witnesses
divides $E(u)$. Since $|E(u)|\le H^{O(1)}$ and $p>H^{1.56}$, this
leaves $O(1)$ possible primes. For each of these witnesses the
minors in $v$ cannot all vanish identically modulo $p$. Indeed divide
the two generators of this one-parameter family by their common
factor modulo $p$. A nonconstant moving part gives a separable map
of degree at most five, so a general member has simple moving roots
disjoint from the fixed roots. If all minors vanished identically in $v$, the multiplicity excess
would therefore come entirely from the fixed part. This gcd is defined over $\F_p$,
so a triple root or a pair of double roots supplies a strong mark
shared by the form and $Zw$. For proportional generators the
nonzero form $Zw\bmod p$ itself would carry the mark. This contradicts
Lemma~\ref{short} since $0<\|Zw\|\ll H^{.95}$. A nonzero minor
leaves boundedly many residues for $v$, and $T=o(p)$.

Finally translate each remaining form by a square of
$\gg (H/\|w\|)^2$ parameter pairs inside the doubled box. The first
assertion bounds the multiplicity of every image by $O(H/\|w\|)$,
giving the estimate.
\end{proof}

\begin{lemma}\label{realcut}
For any fixed nonconstant polynomial $Q$ of degree $d$ in six
variables and $0<\gamma<1$, the number of remaining forms with
$|Q(F/H)|\le H^{-\gamma}$ is $O_Q(H^{5-\gamma/d})$.
\end{lemma}
\begin{proof}
Partition a bounded normalized box into cubes of side
$r=H^{-\gamma}$. On each cube meeting the sublevel set we have
$|Q|\ll_Q r$. There are $O_Q(r^{-6+1/d})$ such cubes, by slicing
in a direction where the leading homogeneous part is nonzero.
On each slice the small-value set has length $O_Q(r^{1/d})$
by factorization over $\C$. Taking $w=Z^4$, each cube in the
original coordinates meets $O((Hr)^4)$ planes of the preceding
type, by fixing its first four coordinates. Use
Lemma~\ref{inputline} to obtain
$O_Q(r^{-6+1/d}(Hr)^5)=O_Q(H^{5-\gamma/d})$ forms.
\end{proof}

\subsection{A double root lifting modulo a square}\label{weaksec}
One further kind of prime can divide $Y$ without being a witness.
The reduction may have only one double root, with that root lifting
to a zero modulo $p^2$. Here a count by determinants alone can fail
when the short vectors do not span the whole lattice.
For $t\in\PP^1(\F_p)$ choose either standard chart in which $t$
is finite, interchanging $X,Z$ if necessary. We call
\begin{equation}\label{weak}
 F(t,1)\equiv0\bmod p^2,\qquad F_X(t,1)\equiv0\bmod p
\end{equation}
a \emph{weak mark}. Taylor expansion shows independence of the lift
of $t$. The chain rule shows invariance under changes of chart
and invertible integral changes of coordinates. These statements
also hold with $h,h^2$ in place of $p,p^2$ for a prime power $h$
and $t\in\PP^1(\Z/h\Z)$.

\begin{lemma}\label{weaklarge}
We can discard all remaining forms with a weak mark at a prime
$H^{1/2}\le p\le H^{2.46}$.
\end{lemma}
\begin{proof}
Fix a lift of $t$ in the chosen chart. For any prime power $h$ the map
\[
 F\longmapsto \big(F(t,1)\bmod h^2,F_X(t,1)\bmod h\big)
       \in \Z/h^2\Z\times\Z/h\Z
\]
is onto by varying the linear and constant terms. This works for
quartics as well. In particular the lattice for $h=p$ has index $p^3$.

Work in dyadic ranges $p\asymp P$. For each of the $O(P^2)$ marks let $l$ count the
successive minima at most $4H$, and put $A=\lambda_1\cdots\lambda_l$.
There are $O(H^l/A)$ lattice points in the doubled box. We need
only consider lattices with an irreducible form in the box, so
$l\ge1$ and the span of the first $l$ vectors contains that form.

\smallskip\noindent
\emph{Full rank.}
If $l=6$, the determinant gives $A\gg p^3$, hence in total
$O(H^6/P)$ points, sufficient for $P\ge H^{1.05}$. For $P<H^{1.05}$
in this rank, the quartic version of \eqref{weak} has index $p^3$ in five variables.
Minkowski gives a nonzero quartic $w$ of size $O(P^{3/5})$.
Both $Xw,Zw$ preserve \eqref{weak}, so Lemma~\ref{inputline} improves
the total to $O(H^5 P^{-2/5})$.

\smallskip\noindent
\emph{Five short directions.}
Suppose $l=5$. The marks with $A\ge p^{2.01}$ cost
$O(H^5 P^{-.01})$. Otherwise form the nonzero normal of signed
maximal minors of the five short vectors. It has size $O(A)$
and its dot product with any lattice vector is a determinant
of six lattice vectors, hence divisible by $p^3$. Testing on $p^2\Z^6$ writes the normal as
$p u$, where $0<\|u\|\ll A/p$ and $u$ annihilates the lattice
modulo $p^2$. In ascending coefficient order, factoring this
functional through the two congruences gives
\begin{equation}\label{dual}
 u_j\equiv b t^j+p e j t^{j-1}\pmod {p^2},
 \qquad 0\le j\le5,
\end{equation}
with zero derivative term at $j=0$. Here $b,e$ are local
parameters unrelated to the coefficients of $F$. Either chart may be used.

If $p\mid b$, write $u=pz$. Then $A\gg p^2$ and
$0<\|z\|\ll p^{.01}$. By \eqref{dual}
\[
 z_0 t^2-2z_1 t+z_2\equiv0\bmod p.
\]
This is a nontrivial equation since $z_0,z_1$ determine all
coordinates modulo $p$. Thus the first three entries leave
$O(p^{.03})$ possible residues $t$.

If $p\nmid b$, we have $u_j\equiv b(t+pe/b)^j\bmod p^2$.
Consider the four consecutive windows of length three in $u$.
If all are proportional to the first, then $u_0\ne0$ forces
$u$ to be a geometric progression over $\Q$, possibly of ratio
zero. Indeed $u_0u_{j+1}=u_1u_j$ for $0\le j\le3$, and the last
window gives $u_0u_5=u_2u_3$. Orthogonality to the short span would give a rational root
of $F$. Otherwise take the cross product of the first window and
one independent of it. It is a nonzero vector in $p^2\Z^3$,
so $p^2\ll(A/p)^2$, giving $A\gg p^2$. Dividing by $p^2$ gives a nonzero integral vector of
size $O(p^{.02})$ orthogonal to the first window, hence modulo $p$
to $(1,t,t^2)$. Its size is less than $p$ for large $p$,
so it gives a nonzero polynomial modulo $p$ of degree at most two.
The $O(p^{.06})$ possible vectors thus allow $O(p^{.06})$ values of $t$.
Together the two cases for $A<p^{2.01}$ cost $O(H^5 P^{-.94})$.

\smallskip\noindent
\emph{At most four short directions.}
We record the resultant bound underlying the lower ranks.
Two integral binary forms $u,v$ of degrees $d,e\ge1$ with $d+e\ge3$, both
satisfying \eqref{weak}, obey
\begin{equation}\label{result}
 p^4\mid\operatorname{Res}(u,v).
\end{equation}
Translate $t$ to zero. In the Sylvester matrix with columns
the shifts of the two polynomials, extract $p^2,p$ from the
constant and linear rows. The first three rows now have support
modulo $p$ on only the two unshifted columns. Indeed a shift by
one gives $0,u(0)/p,u'(0)$ there, and a shift by two gives
$0,0,u(0)$, with the same formulas for $v$. This supplies the
fourth factor $p$. If one form only vanishes modulo $p$ at $t$
and the other satisfies \eqref{weak}, the resultant is divisible
by $p^2$. After extracting $p$ from the constant row, the first
two rows have support modulo $p$ only on the unshifted column
of the first form.

For $l=1$ there are at most two forms of content one on the
line, so $O(P^2)\ll H^{4.92}$ suffices. For $2\le l\le4$ we prove
\begin{equation}\label{margin}
 A H^{5-l}\gg p^{2+1/160}.
\end{equation}
This bounds the total for $p\asymp P$ by $O(H^5P^{-1/160})$.
Recall that $H\ge p^{50/123}$ and $\lambda_l\le4H$.

The short span contains an irreducible form and has no common
factor. A bounded integral combination of the short vectors is
therefore coprime to the first vector, by avoiding at most five
proper linear subspaces. Applying \eqref{result} and the bidegree
of the resultant gives $\lambda_1\lambda_l\gg p^{4/5}$. For
$l=2$ this gives $AH^3\gg p^{4/5}H^3$. For $l=3$ we have also
$\lambda_2\gg p^{4/5}/H$, so $AH^2\gg p^{8/5}H$. If $l=4$ and
the first three vectors have no common factor, the same argument
gives $\lambda_1\lambda_3\gg p^{4/5}$. Thus $AH\gg p^{8/5}H$
again. All these bounds imply \eqref{margin} since
$8/5+50/123-2=4/615>1/160$.

It remains to treat $l=4$ when the first three vectors are $w v_i$
for a nonconstant primitive homogeneous gcd $w$. The $v_i$ are
integral and have no common factor. Write $d=\deg w$, $W=\|w\|$,
$B=\prod_{i=1}^3\|v_i\|$ and $T=\lambda_4$. Independence gives
$1\le d\le3$. By \eqref{mult} we have
$\lambda_i\asymp W\|v_i\|$ for $i\le3$, hence $T/W\gg B^{1/3}$.
Since $10-3d>0$, we obtain
\[
 AH\gg W^3 BT^2
   = B(W^5T^d)^{5/(5+d)}(T/W)^{(10-3d)/(5+d)}
   \gg (W^5T^d)^{5/(5+d)}B^{25/(3(5+d))}.
\]
If $w$ satisfies \eqref{weak}, a resultant with a coprime bounded
combination of the four vectors gives $W^5T^d\gg p^4$, whence
$AH\gg p^{5/2}$. If $w(t)\not\equiv0\bmod p$, each $v_i$ satisfies
\eqref{weak}. Applying \eqref{result} to $v_1$ and a coprime bounded
combination of the $v_i$ yields
$\lambda_1\lambda_3\gg \|v_1\|\max_i\|v_i\|\gg p^{4/(5-d)}$,
so $A\ge(\lambda_1\lambda_3)^2\gg p^2$.

In the last case $w(t)\equiv0\bmod p$ but $w$ fails \eqref{weak}.
A resultant with $w$ now gives $W^5T^d\gg p^2$. The value or
derivative condition on $w v_i$ forces $v_i(t)\equiv0\bmod p$
for all three indices. We claim
\begin{equation}\label{bres}
 B\gg\begin{cases}p^{1/4}&d=1,\\ p^{1/2}&d=2,\\ p&d=3.\end{cases}
\end{equation}
For $d=1$ take a bounded integral combination $v$ of $v_2,v_3$
coprime to $v_1$. Each irreducible factor of $v_1$ excludes at
most one projective ratio since $\gcd(v_1,v_2,v_3)=1$. Then
$\|v_1\|\|v\|\ll B$ and $\operatorname{Res}(v_1,v)$ is a nonzero
multiple of $p$ of size $O(B^4)$.
For $d=3$ the nonzero determinant of the three quadratics is
divisible by $p$. For $d=2$ take the normal of signed minors
of the three cubics. It is nonzero of size $O(B)$. If it vanishes
modulo $p$, then $B\gg p$. Otherwise it is proportional modulo
$p$ to $(1,t,t^2,t^3)$. Thus all order-two minors of the
two-by-three Hankel matrix of its entries vanish modulo $p$.
If all vanished over $\Q$, the normal would be proportional to
$(1,z,z^2,z^3)$ for some $z\in\Q$ or, if its first entry were
zero, to $(0,0,0,1)$. Either would give a common projective
root of the cubics. This gives $B^2\gg p$.

Inserting \eqref{bres} in the product estimate for $AH$ yields
exponents $145/72$, $85/42$, $55/24$ respectively, all greater
than $2+1/160$. This proves \eqref{margin}.
\end{proof}

\section{The quintic discriminant and a surface of degree twelve}\label{recover}

We retain the notation of Section~\ref{mark}. Our goal is to find
an integral polynomial $V$ of degree six for which $V(F)/Y$ has
small denominator. We shall show that, with few exceptions, the
part of $Y$ supported on primes at most $H$ is small and the
remaining part is squarefree and divides $V(F)$.

\subsection{Products of local conditions}\label{mixedsec}
Apply Lemma~\ref{realcut} to $\Delta$ with $\gamma=.004$.
By \eqref{square} we may suppose
\begin{equation}\label{Ylower}
 Y\ge H^{4-.002}.
\end{equation}
Let $m$ be the part of $Y$ supported on $p\le H$. We first show
that $m\le H^\beta$ after discarding $O(H^{5-1/3000})$ forms.
The issue is to control
large powers of small primes, even at primes unramified in $K$.

If $p>5$ divides $Y$ with $p\nmid R_5(F)$ and $i_p=1$, then
$j_p=0$ by \eqref{inertia}, so $p\nmid s$. Thus $p^2\mid\Delta$.
The unique double root is rational modulo $p$ and gives a weak
mark. Indeed move infinity away from the roots modulo $p$ by a
unimodular change of variables, translate the double root to zero
and use Hensel factorization. The quadratic cluster has equation
$x^2+u x+v$ with $p\mid u,v$. All other discriminants and pairwise
resultants are units. Hence $p^2\mid u^2-4v$, so $p^2\mid v$.

We count the two kinds of marks together. Write $h=h_1h_2$ with
$(h_1,h_2)=1$, where $h_1$ is squarefree and prime to $30$.
Prescribe a strong mark at each $p\mid h_1$ and a weak mark
modulo $p^{v_p(h_2)}$ at each $p\mid h_2$. If $h_1h_2^2\le H$,
the number of remaining forms, summed over all choices of marks, is
\begin{equation}\label{marksmall}
       \ll H^{5+o(1)} h_1^{-6/5}h_2^{-7/5}.
\end{equation}
Indeed, the total density of the strong conditions is
$\ll H^{o(1)}h_1^{-2}$ by \eqref{four}. Each choice of projective
residues for the weak conditions gives index $h_2^3$, and there
are at most $2^{\omega(h_2)}h_2$ choices, where $\omega$ counts
distinct prime factors. The densities multiply by the Chinese
remainder theorem. Completing residues modulo $h_1h_2^2$ in the
doubled box therefore gives $O(H^{6+o(1)}h^{-2})$ incidences.

For each choice the corresponding lattice of \emph{quartics} has
index at most $h_1^4h_2^3$. A triple linear factor imposes three
conditions, a squared quadratic four, and the weak congruences
have the same index as for quintics. Minkowski gives a nonzero
quartic $w$ of size $O(h_1^{4/5}h_2^{3/5})=O(H^{4/5})$.
Since $Xw,Zw$ preserve the marks, Lemma~\ref{inputline} gives a
factor $O(h_1^{4/5}h_2^{3/5}/H)$ before summation, proving
\eqref{marksmall}. Summing over at most $2^{\omega(h)}$ factorizations gives
\begin{equation}\label{mixedmarks}
                      \ll H^{5+o(1)}h^{-6/5}.
\end{equation}

First discard the forms with some $p\mid m$ exceeding $H^\lambda$.
Then $p>5$ and $p\nmid R_5(F)$ for large $H$, so $p$ supplies
a strong or a weak mark. Apply \eqref{mixedmarks} at $h=p$,
using Lemma~\ref{weaklarge} instead for weak marks above $H^{1/2}$.
Summing \eqref{mixedmarks} over $h\ge H^\lambda$ costs
$O(H^{5-\lambda/5+o(1)})$.

Now take the product of \emph{all} primes $p>5$ dividing $m$ but
not $R_5(F)$. If it reaches $H^\lambda$, some subproduct $h$ lies
in $[H^\lambda,H^{2\lambda}]$. Assign each factor with $i_p\ge2$
to $h_1$ and the others to $h_2$. Since $h_1h_2^2\le H^{4\lambda}$,
the same sum applies. Hence we may assume
\begin{equation}\label{smallrad}
       \operatorname{rad}(m):=\prod_{p\mid m}p\le30R_5(F)H^\lambda\le30H^{\lambda+\kappa}.
\end{equation}

\subsection{High powers}
Put
\[
 D_0(T)=\Delta(a,b,c,d,e,T),\qquad
 R(a,b,c,d,e)=\operatorname{Res}_T(D_0,D'_0).
\]
The polynomial $D_0$ has degree four in $T$ with leading coefficient
$5^5a^4$, and specializes at $X^5-X+T$ to $3125T^4-256$.
Thus $R$ is nonzero, homogeneous of degree
$d_R=3\cdot8+4\cdot7-4\cdot3=40$ by scaling.
Discard $R=0$ by Lemma~\ref{realcut} with $\gamma=.04$.

For fixed first five coefficients there are now $O(1)$ possible
last coefficients. Indeed any witness $q$ divides $R$. At $i_q\ge2$
the Sylvester matrix of the partial derivatives has corank at least
two. Its determinant is a nonzero constant times $\Delta$ in these
characteristics, so all first partial derivatives of $\Delta$ vanish
there. Hence $D_0(f)\equiv D'_0(f)\equiv0\bmod q$. The integer
$R$ has size $H^{O(1)}$, giving only boundedly many possible
$q>H^{1.56}$. Each gives at most four residues for $f$, since
$0<|a|\le H<q$.

For every $p\mid m$, including $p\le5$ and $p\mid R_5(F)$, put
$e_p=v_p(Y)$. Assign $p$ to the set $\mathcal R$
if $p^{e_p}\mid R$, and to $\mathcal W$ otherwise. We first show
that each $p\in\mathcal W$ gives a weak mark at modulus
$p^{\lfloor e_p/2\rfloor}$ when $e_p\ge2$.
Indeed $v_p(D_0(f))\ge 2e_p-1$ by \eqref{square}. The resultant
identity forces $v_p(D'_0(f))\le e_p-1$, so the strong form of
Hensel's lemma gives a root $f'\in\Z_p$ of $D_0$, simple over
$\Q_p$, with
\[
 v_p(f'-f)\ge v_p(D_0(f))-v_p(D'_0(f))\ge e_p.
\]
By the corank criterion in characteristic zero the resulting
quintic over $\Q_p$ has just one double root and is otherwise
separable. Uniqueness makes this root rational over $\Q_p$.
Choose primitive $\Z_p$-coordinates for the root and a chart
in which it is integral. Changing $f'$ back to $f$ changes both
the value and the first derivative by multiples of $p^{e_p}$.
Since $2\lfloor e_p/2\rfloor\le e_p$, this proves the claim even
at the primes $2,3,5$.

If $\prod_{p\in\mathcal W}p^{\lfloor e_p/2\rfloor}\ge H^\lambda$,
extract a divisor $h\in[H^\lambda,H^{2\lambda}]$ by adjoining
one prime at a time. The weak marks descend to every smaller
prime power by Taylor expansion. Summing \eqref{marksmall} with
$h_1=1$ and $h_2=h$ lets us discard these forms. By \eqref{smallrad},
\[
 \prod_{p\in\mathcal W}p^{e_p}\le H^{2\lambda}\operatorname{rad}(m)
 \le 30H^{3\lambda+\kappa}.
\]

Put $\theta=.12$. If $\prod_{p\in\mathcal R}p^{e_p}\ge H^\theta$,
we can similarly extract a divisor
\[
 H^\theta\le h\le H^{\theta+\lambda},\qquad
 h\mid R,\qquad \operatorname{rad}(h)\le30H^{\lambda+\kappa}.
\]
There are at most $H^{\lambda+\kappa+o(1)}$ possible $h$. Indeed,
for fixed radical $r\le30H^{\lambda+\kappa}$ the number of integers
up to $H$ supported on its prime divisors is at most
$H^\eps\prod_{p\mid r}(1-p^{-\eps})^{-1}=H^{\eps+o(1)}$
for each fixed $\eps>0$, since $\omega(r)=o(\log H)$.

Choose a primitive integral direction where $R$ takes a nonzero
value $A$ and complete it to a unimodular basis. On each parallel
line $R$ has degree $d_R$ and leading coefficient $A$. Its zeros
modulo $p^v$ lie in at most $d_R$ classes modulo
$p^{\max(0,\lceil(v-v_p(A))/d_R\rceil)}$, by factoring over
$\overline{\Q}_p$ and using the ultrametric inequality. Thus
the proportion of zeros modulo $h$ is
$\ll_A d_R^{\omega(h)}h^{-1/d_R}$. Complete residues modulo
$h\le H$ in the first five coordinates and use the bounded
number of last coefficients. Summation over these $h$ saves
$\theta/40-\lambda-\kappa-o(1)=.0005-o(1)$.

Since $\theta+3\lambda+\kappa=.1265<\beta$, the remaining forms satisfy
\begin{equation}\label{smallm}
 m\le H^\beta .
\end{equation}

\subsection{The remaining primes}
Fix a witness $q\mid C_2$. If $p>H$ divides $Y$ and $p\ne q$,
then $pq\mid Y$, so \eqref{gap} and \eqref{square} give
$p\ll H^{4+\eta/2-1.56}=o(H^{2.46})$. Lemma~\ref{weaklarge}
excludes $i_p=1$ by the weak mark constructed in Section~\ref{mixedsec},
since $p\nmid R_5(F)$. Thus every prime $p>H$ dividing $Y$ is a witness.

Since $p\nmid s$ for $p>H$, we have $v_p(\Delta)=2v_p(Y)$.
A T prime occurs only once in $Y$ since $2(2.36)>4+\eta/2$.
If a D prime $p$ occurs twice or more, then $p^3>Y$ by \eqref{gap} and \eqref{square},
so $v_p(Y)=2$, $v_p(\Delta)=4$ and $p\ll H^{2+\eta/4}$.

If the two double roots are rational modulo $p$, Hensel factorization
gives two quadratic factors and one linear factor, with pairwise
unit resultants. At least one quadratic discriminant is divisible
by $p^2$, giving a weak mark as in Section~\ref{mixedsec} and
contradicting Lemma~\ref{weaklarge}. Otherwise the two quadratic
factors are conjugate over the unramified quadratic extension.
Their discriminant valuations are both two, so their roots lie in
an unramified extension, since $p$ is odd and only square roots
of units need be adjoined. Hence $j_p=0$ and $p\ne q$.
Now $p^2q\mid Y$ contradicts $3(1.56)>4+\eta/2$. We have proved
\begin{equation}\label{remaining}
 Y=m\prod_{p\in\mathcal P}p,\qquad
 \mathcal P\ne\varnothing,\qquad
 \mathcal P=\{p>H:p\mid Y\}.
\end{equation}

\subsection{The first subdiscriminant}\label{double}

Let $\alpha_1,\ldots,\alpha_5$ be the roots of $F(X,1)$, with
multiplicity. Put
\[
 V(F)=a^6\sum_{i=1}^5
  \prod_{\substack{j<k\\j,k\ne i}}(\alpha_j-\alpha_k)^2.
\]
This is an integral form of degree six in the coefficients. Indeed
the symmetric polynomial has degree at most six in each root, so
its expression in the elementary symmetric functions has ordinary
degree at most six, by successive cancellation of leading monomials
in lexicographic order. Equivalently, by Cauchy--Binet,
\[
 V=a^6\det\Big(\sum_{i=1}^5\alpha_i^{j+k}\Big)_{0\le j,k\le3}.
\]
At a quintic with just one double root and
$a\ne0$, two equal nonzero terms survive. In particular $V$ and
$\Delta$ are coprime over $\C$, since the projective zero set of
$\Delta$ is the irreducible image of $(L,G)\mapsto L^2G$ on
$\PP^1\times\PP^3$.

For every $p\in\mathcal P$ we have $p>H$, so $p\nmid a$, and the
reduction has at most three distinct roots. Every term vanishes.
Thus \eqref{Ylower}, \eqref{smallm} and \eqref{remaining} give
\begin{equation}\label{quotient}
 z=\frac{mV(F)}Y\in\Z,\qquad
 |z|\ll H^{2+\beta+.002}.
\end{equation}
The fraction $z/m$ need not be reduced, and $z=0$ is allowed.
Keeping $m$ as a projective coordinate lets us count all possible
denominators on a single surface.

\subsection{Choosing the planes}
There is a finite list of rational two-dimensional subspaces $W$
of the coefficient space such that for each $F$ with $\Delta(F)\ne0$
some $W$ on the list satisfies both conditions
\begin{equation}\label{planes}
 \gcd(\Delta|_W,V|_W)=1,\qquad
 \Delta(F+t w)\text{ is nonsquare in }\C[t]
 \quad(0\ne w\in W_{\C}).
\end{equation}
Here and below coprimality is geometric. The first condition holds
for a general $W$ since a general line in $\PP^5$ misses the common
zero locus of dimension three.

Fix $F$ over $\C$. The directions $[w]\in\PP^5$ giving a square
form a closed set, by homogenization to a binary octic and
projectivity of the squaring map on quartics. We show that its
dimension is at most three. Take a direction in this set.
When $g=\gcd(F,w)$ has degree at
least two this follows at once since $g$ has finitely many choices
up to scalars. Otherwise write $F=gQ$, $w=gP$, where $P,Q$ have
degree $d\ge4$. The polynomial $\Delta(w-uF)=u^8\Delta(F-w/u)$
is a square. If $g$ is linear, it equals
$\disc(P-uQ)\operatorname{Res}(g,P-uQ)^2$ up to a nonzero scalar.
The resultant is nonzero as a polynomial since $F$ is squarefree.
Thus in either case $\disc(P-uQ)$ is a square up to a constant.

The map $P/Q$ has simple poles. At any finite branch value the
order of the discriminant is the sum of $e-1$ over the points of
ramification index $e$ above it. Indeed the local model $v\mapsto v^e$
contributes $e-1$ and distinct clusters have unit resultant, after
a change of chart if needed. Each such sum is even, so there are
at most $d-1$ branch values by Riemann--Hurwitz.

For fixed $Q$ and branch values there are only finitely many $P$.
Label all the distinct ramification points $x_i$, their indices
$e_i$ and their images $u_i$. The indices and assignments of
images have only finitely many possibilities. For each, consider the
incidence of coprime numerators $P$ and distinct $x_i$ off the
poles where $P-u_iQ$ has order exactly $e_i$ at $x_i$.
In a tangent vector, $\dot P$ vanishes to order at least $e_i-1$
at $x_i$ by differentiation of these conditions. Since
$\sum_i(e_i-1)=2d-2>d$, we have $\dot P=0$. Differentiating the
last vanishing derivative now gives $\dot x_i=0$ for every $i$.
Thus the incidence is zero-dimensional and of finite type.
Varying the branch values gives dimension at most $d-1\le4$
for the affine numerators. This family is stable under nonzero
scaling, giving dimension at most three for the directions.

A general projective line therefore misses all square directions.
Both failures of \eqref{planes} can be detected by a point
$[w]\in\PP(W)$. Either $\Delta(w)=V(w)=0$ or $\Delta(F+tw)$
is a square. Each incidence is closed, and the projection forgetting
$[w]$ is proper because the directions are projective. Thus
\eqref{planes} is open in $(F,W)$. For each $F$ we can choose a rational $W$ by
Zariski density in the Grassmannian. The opens in $F$ so obtained
cover $\{\Delta\ne0\}$ and admit a finite subcover. In particular
the changes of integral coordinates below have bounded entries.

\subsection{Counting on a plane}
Fix $s$ and one of the spaces $W$, retaining only the forms for
which \eqref{planes} holds. Extend a basis of the saturated lattice
$W\cap\Z^6$ to a unimodular basis. Fixing the four complementary
coordinates in $O(H^4)$ ways leaves two integer coordinates
$|x|,|y|\ll H$. Write $D(x,y)$ and $V(x,y)$ for the restrictions
of $\Delta$ and $V$ to this affine plane.

\smallskip\noindent\emph{The surface and its heights.}
By \eqref{planes} the restrictions $\Delta|_W,V|_W$ are nonzero
and coprime. They are the leading forms of $D,V$, of degrees
eight and six. Any nonconstant common factor of $D,V$ would give
a common factor of their leading forms. On any plane containing a retained
point, $D$ is nonsquare in $\C(x,y)$. Otherwise unique factorization
would make it a square in $\C[x,y]$, contradicting \eqref{planes}
on any line through that point. Thus
$sD(x,y)u^2-V(x,y)^2$ is irreducible over $\C(x,y)$ as a
polynomial in $u$, and primitive over $\C[x,y]$.

Write $D_h,V_h$ for the homogenizations in $M,X_1,X_2$. By Gauss's
lemma the projective closure
\[
 \mathcal X:\qquad s M^2 D_h(M,X_1,X_2) Z^2=V_h(M,X_1,X_2)^2
\]
is a geometrically integral surface of degree twelve in $\PP^3$.
There is no factor $M$, since $V_h(0,X_1,X_2)\ne0$ as a polynomial.
By \eqref{quotient} each retained pair gives a rational point
\[
        [1:x:y:V/Y]=[m:mx:my:z]\in\mathcal X.
\]
Dividing by $\gcd(m,z)$ can only decrease the coordinates in
absolute value. Thus we may use bounds $B_i$ equal to a fixed
constant times
\[
               (H^\beta,H^{1+\beta},H^{1+\beta},H^{2+\beta+.002}).
\]

Put $B=\prod_i B_i$ and let $T$ be the largest value of a monomial
occurring in the equation at these bounds, ignoring its coefficient.
The terms from $V_h^2$ have maximum weight $H^{12+12\beta}$
up to a constant. Those from $M^2D_h Z^2$ attain their maximum
at a term of $D_h$ of degree eight in $X_1,X_2$. Hence
\[
       B\asymp H^{4+4\beta+.002},\qquad T\asymp H^{12+12\beta+.004}.
\]
Apply Salberger's theorem \cite[Notation~1.1 and Theorem~1.2]{Sal}
with dimension two and degree twelve. It gives a homogeneous
polynomial over $\Q$ vanishing on every rational point of $\mathcal X$
in this box but not
on $\mathcal X$ identically. Its degree $b$ satisfies
\begin{equation}\label{salexp}
 b\ll 1+(B/T^{1/12})^{1/(2\sqrt{12})}\log B
 \ll H^{(3+3\beta+.002-.004/12)/(2\sqrt{12})}\log H
 \ll H^{.49}.
\end{equation}
The exponent before the logarithm is strictly below $.49$ since
$(3.392-.004/12)^2<48(.49)^2$. The constant is uniform in $s$
and the plane, and the theorem requires no smoothness.

\smallskip\noindent\emph{Projection to the plane.}
Dehomogenize the auxiliary polynomial at $M=1$, obtaining
$G(x,y,u)$. Its class in the quadratic extension
$\C(x,y)(u)$ is nonzero, since the chart $M\ne0$ is dense in
$\mathcal X$ and the auxiliary hypersurface does not contain
$\mathcal X$. The nontrivial automorphism sends $u$ to $-u$. Write
$G(x,y,u)G(x,y,-u)=\sum_{j=0}^b g_j(x,y)u^{2j}$.
Substituting $u^2=V^2/(sD)$ and clearing denominators gives
\[
                  \sum_{j=0}^b g_j(x,y)V^{2j}(sD)^{b-j}=0
\]
at all retained pairs, since $sD\ne0$ there. The left side is
a nonzero polynomial, being $(sD)^b$ times a nonzero norm.
This remains a valid equation at $V=0$. As $\deg g_j\le2b-2j$,
each term has degree at most $2b-2j+12j+8(b-j)\le12b$.

The distinct geometric components of this plane curve have total
degree $E\le12b$. A component of degree $e$ not defined over $\Q$
has at most $e^2$ rational points, by intersection with a distinct
Galois conjugate. On each component defined over $\Q$ of degree
$e\ge2$ the integral point estimate of Binyamini, Cluckers and Novikov
\cite[Theorem~2, (27)]{BCN} gives $O(e^2H^{1/e}(\log H)^C)$
points, with $C$ absolute. For $e\le\log H$ use $e^2\le e\log H$.
For $e>\log H$ use $H^{1/e}\ll1$ and sum the squares of the degrees.
The nonlinear components thus contribute
\[
           \ll (EH^{1/2}\log H+E^2)(\log H)^C\ll H^{.99+o(1)}.
\]

On a line with at least two contributing points choose one as
origin $F$. The primitive integral direction $w$ in the plane
has size $O(H)$, and all other points have the form $F+tw$,
$t\in\Z$, $|t|\ll H$. By \eqref{planes}, $s\Delta(F+tw)$ has
nonconstant squarefree part. Its coefficients and those of its
primitive factors are $H^{O(1)}$ by \eqref{mult}, so only $O(1)$
primes in $[\sqrt H,2\sqrt H]$ divide its content, the leading
coefficients, or the discriminant of its radical. At every other
prime $\ell$ the Weil bound for quadratic characters leaves at
most $\ell/2+O(\sqrt\ell)$ residue classes for $t$.

Let $\mathcal T$ consist of the parameters of the retained points
on this line. Put $N=\#\mathcal T$ and $\nu_\ell=\#(\mathcal T\bmod\ell)$. Orthogonality and
Cauchy--Schwarz give
\[
 \sum_{a=1}^{\ell-1}\left|\sum_{t\in\mathcal T}
    \exp(2\pi i at/\ell)\right|^2\ge(\ell/\nu_\ell-1)N^2\gg N^2.
\]
The frequencies over all good primes are $1/(4H)$-separated
modulo one. The additive large sieve \cite{Gal} bounds the sum
over these primes by $O(HN)$, giving $N\ll\sqrt H\log H$.

There are at most $E$ lines, and each pair $(x,y)$ determines
the form. The bound for fixed $s$ on one plane is thus
$O(H^{.99+o(1)})$. Summing over the $O(H^4)$ planes for each
of the finitely many $W$ and the $O(H^\eta)$ values of $s$
gives $O(H^{4.991+o(1)})$ forms.
Among the preceding estimates, the ones closest to the required
bound give a saving, before the $o(1)$ losses, of at least
\[
 \min\{\kappa,\ \sigma-\eta,\ \alpha/10-\sigma-\eta,\ .004/8,\
       \lambda/5,\ \theta/40-\lambda-\kappa\}
 =.0004>1/3000.
\]
Here \eqref{margin} saves at least $1/320$ since $P\gg H^{1/2}$.
This proves Proposition~\ref{quinticprim}.

\smallskip\noindent\emph{Completion in low degrees.}
For $n=3,4$ sum \eqref{rambound} over the indicated range of $r$.
For $n=5$ suppose $R_5(F)\le H^{1/3000}$. On irreducible forms
of content $m\le H^{1/3}$ we have
\[
 R_5(F/m)=R_5(F)\le H^{2\kappa/3}\le(H/m)^\kappa .
\]
Summing Proposition~\ref{quinticprim} at height $H/m$ costs
$O(H^{5-1/3000})$. The larger contents contribute at most
$O(H^6\sum_{m>H^{1/3}}m^{-6})=O(H^{13/3})$.
A primitive linear factor of height $h$,
including $Z$, leaves a quartic cofactor $G$ with
$R_4(G)\le5R_5(F)$. By \eqref{rambound} the cost is
$\ll H^{1/3000}\sum_{h\ll H}h(H/h)^{3.69}\ll H^{3.7}$.
The other reducibles cost $O(H^4)$ by \eqref{reducible} with
$j=2$, since the dyadic sum converges. This proves
\eqref{ramshort} through degree five.

\section{Fourier estimates for the discriminant character}\label{localapp}

We now turn to the proof of \eqref{rambound} for $n\ge6$, independent
of the quintic argument. The square sieve in Section~\ref{sieveapp}
leads to correlations $C(h,m)$ with a shift $h$ and an additive
frequency $m$. We need an average over a short box of shifts for
certain special $m$, and a pointwise bound elsewhere. The two
estimates have different geometric origins. For the average we
order the roots of one binary form. For the pointwise bound we
study the two forms together at infinity.

\subsection{A fourth moment for binary forms}\label{sec:moment}

In this section $n\ge6$. Let $k_0=\F_q$ have characteristic $p$
sufficiently large in terms of $n$.
Write $V_i$ for the space of binary forms of degree $i$, over
$k_0$ or the indicated base field. Put
$V=V_n$, $N=n+1$, and $\psi(F)=\chi(\Delta(F))$, where the
quadratic character is extended by zero. For a nontrivial additive
character $e$ of $k_0$ use the normalization
\[
 \widehat\psi(m)=q^{-N}\sum_{F\in V}\psi(F)e(m(F)),\qquad
 C(h,m)=q^{-N}\sum_{F\in V}\psi(F)\psi(F+h)e(m(F)).
\]
All constants below are independent of the extension degree of $k_0$.

\begin{proposition}\label{fourthmoment}
For $n\ge6$ we have
\[
 \sum_{m\in V^\vee}|\widehat\psi(m)|^4\ll_n q^{-6},
 \qquad
 \sup_{m\in V^\vee}\mathbb E_{h\in V}|C(h,m)|^2\ll_n q^{-6}.
\]
\end{proposition}

\begin{proof}
The second assertion follows from the first. Fourier transformation
in $h$ and Parseval give the sum
$\sum_u|\widehat\psi(u)\widehat\psi(m-u)|^2$,
and Cauchy--Schwarz applies.

\medskip\noindent\emph{Symmetric hyperplane sections.}
Write $Y=(\PP^1)^n$ with the factors parametrizing projective
linear forms, and
\[
 X_m=\{(L_1,\ldots,L_n)\in Y:m(L_1\cdots L_n)=0\},\qquad d=n-1.
\]
Write $H^j$ for geometric $\overline{\Q}_\ell$-cohomology with
$\ell=3$, and use a subscript $-$ for the
sign summand under $S_n$. We have
\begin{equation}\label{momenttrace}
 \widehat\psi(m)=q^{-n}\sum_j(-1)^j
    \operatorname{Tr}(\operatorname{Frob}_q\mid H^j(X_m)_-).
\end{equation}
Indeed on $V$ use the proper map
$r:\operatorname{Tot}(\mathcal O_Y(-1,\ldots,-1))\to V$
from the tautological line over the product map $Y\to\PP(V)$.
Over $F\ne0$ its fiber is the set of orderings of the factors.
The sign summand has trace $\psi(F)$ by the Vandermonde formula,
and vanishes at a repeated root since the stabilizer contains a
transposition. At zero it vanishes too, since $H^*(Y)$ is a tensor
power of a two-dimensional space in even degrees and $n>2$.
Now integrate the pullback of the additive sheaf
$\mathcal L_e(m(F))$ along the bundle projection to $Y$.
The compact direct image vanishes outside $X_m$ by acyclicity
on a line with nontrivial linear phase. On $X_m$ it is canonically
$\overline{\Q}_3[-2](-1)$ by the relative trace isomorphism,
so it is the closed pushforward of this complex.
Taking the sign summand and applying the trace formula gives
\eqref{momenttrace}. This calculation uses all geometric orderings,
including those permuted nontrivially by Frobenius.

We need the strict support bound
\begin{equation}\label{momentperv}
 \codim_{V^\vee}\{m:H^{d+j}(X_m)_-\ne0\}\ge j+1\qquad(j>0).
\end{equation}
The rank loci here have bounded complexity. For the proper family
of sections over $\Z[1/\ell]$, take a finite stratification on
which the higher direct images with $\F_\ell$ coefficients are
lisse \cite[Exp.~XVII, Th.~5.3.6]{SGA4}. The coefficient exact
sequences give the same property modulo every $\ell^a$ by induction,
since finite locally constant sheaves are stable under extensions,
kernels and cokernels of maps between them. Proper base change
and passage to the limit identify the fiber cohomology along
\'etale paths in each stratum, compatibly with $S_n$. We take
the sign projector only over $\Q_\ell$.

To prove \eqref{momentperv}, consider
$\mathcal P=(Rr_*\overline{\Q}_\ell[N])_-$. This is a geometrically
simple perverse sheaf. Indeed, off zero the map is finite
from a smooth variety, hence small, and the sign summand is the
intermediate extension of a rank-one local system. At zero the stalk
and, by duality, the costalk vanish. The Fourier--Deligne transform
with shift $[N]$ preserves geometric simplicity and perversity
\cite[1.3.2.3--4]{Laumon}. Its stalk at $m$ is
\[
 R\Gamma(X_m,\overline{\Q}_\ell)_-[2n](-1),
\]
by the same integration, now with two shifts by $N$.

To prove full support, we compute the Euler characteristic of
the sign summand for general $m$. Both on $Y$ and on the fixed
locus in $Y$ of each permutation the hyperplanes form a base point
free linear system, since a product of linear forms is nonzero.
Bertini in characteristic zero and spreading out give smooth
sections of the expected dimension. The sign Euler characteristic can likewise be
computed over $\C$ by comparison and proper smooth base change.
A permutation with cycle lengths $a_1,\ldots,a_r$ has fixed locus
a hypersurface of multidegree $(a_1,\ldots,a_r)$ in $(\PP^1)^r$.
By the Lefschetz fixed point formula for a finite-order automorphism
its alternating trace equals the Euler characteristic of this fixed
locus, namely
\[
 \sum_{j=1}^r(-1)^{j-1}j!\,[u^j]\prod_{i=1}^r(2+a_i u)
\]
by adjunction and Gauss--Bonnet. The signed cycle index gives
\[
 \begin{aligned}
 \sum_{b\ge0}\frac{z^b}{b!}\sum_{\tau\in S_b}
   \operatorname{sgn}(\tau)\prod_{C\text{ cycle of }\tau}(2+|C|u)
 &=\exp\!\left(\sum_{a\ge1}\frac{(-1)^{a-1}z^a}{a}(2+a u)\right)
 \\
 &= (1+z)^2\exp\!\left(\frac{uz}{1+z}\right).
 \end{aligned}
\]
Applying the displayed Euler characteristic functional in $u$ gives
$z(1+z)^2/(1+2z)=z+z^3/(1+2z)$. Its coefficient of $z^n$
is $(-2)^{n-3}\ne0$. Thus the transform is an intermediate
extension with full support. Its restriction to the closed
complement of a dense open on which it is shifted lisse lies
in perverse degrees $\le-1$ by \cite[Corollaires~1.4.24--25]{BBD}.
Thus for $j>0$ its ordinary cohomology sheaf in degree
$-N+j$ has support of dimension at most $N-j-1$. Since
$d+j-2n=-N+j$, this is \eqref{momentperv}.

\medskip\noindent\emph{The singular locus.}
For $m\ne0$ put $s=\dim\operatorname{Sing}(X_m)$, with
$s=-1$ for a smooth section. Then
\begin{equation}\label{momentdefect}
 H^i(X_m)_-=0\qquad(i>d+s+1).
\end{equation}
Indeed the constant sheaf of the hypersurface $X_m$ shifted by
$d$ is perverse. For the affine open immersion $j:Y\setminus X_m
\hookrightarrow Y$, the complex $j_!\overline{\Q}_3[n]$ is perverse
by \cite[Corollaires~4.1.3 and~4.1.10(i)]{BBD}. The localization triangle thus
places the constant sheaf on $X_m$ shifted by $n$ in perverse
degrees $[-1,0]$, and the support condition in dimension $n-1$
puts it in degree $-1$.
For its singular locus $Z$ we have $H^j_Z(X_m)=0$ for $j<d-s$,
by left perverse exactness of exceptional restriction to $Z$ and
the ordinary lower bound $-s$ for perverse sheaves on $Z$.
For $i>d+s+1$, we have $i>2s+1$, so
$H^i(X_m)=H_c^i(X_m\setminus Z)$. Its dual up to twist is
$H^{2d-i}(X_m\setminus Z)=H^{2d-i}(X_m)$ by the support
vanishing. This last group is inherited from $Y$ by weak Lefschetz
(the complement of $X_m$ is smooth affine), so has no sign summand.

We show that $s\le n-5$ apart from the following explicit
frequencies. Work over $\bar k_0$. Let $t$ be minimal such that
there is a nonzero $A\in V_t$ with $m(A V_{n-t})=0$, and fix one
such $A$ up to scalar. Then $1\le t\le\lfloor n/2\rfloor+1$
by dimension. Write $b$ for the number of distinct roots of $A$.
The exceptional cases will have $t+b\le4$.

If $m(BV_{n-u})=0$ for a form $B$ of degree $u$ and $t+u\le n+1$,
then $A\mid B$. In fact the sum of the two annihilated spaces is
$G V_{n-\deg G}$ with $G=\gcd(A,B)$, by dimension counting their
intersection using the least common multiple. Now use minimality.
At a tuple with product $F$ and $r$ distinct roots, the affine
tangent directions of the product, including the radial direction,
span $B V_r$ for $B=F/\operatorname{rad}(F)$. This follows by
varying one linear factor at a time, since the $r$ products
$\operatorname{rad}(F)/L$ form a basis in degree $r-1$.
Thus at a singular point $m(BV_r)=0$. If $r\ge t-1$ we have
$A\mid B$, so $F$ is divisible by $A\operatorname{rad}(A)$.
Such tuples have dimension at most $n-t-b$ by finiteness of the
product map. For $r\le t-2$ each multiplicity pattern has at most
$r-1\le t-3\le n-5$ parameters after imposing $m(F)=0$. This
equation is nontrivial on each pattern since its closure contains
all pure powers, which span $V$ in characteristic $>n$.
This proves the claim.

For $t+b\ge5$ let $j\ge0$ be the largest index with
$H^{d+j}(X_m)_-\ne0$, taking $j=0$ if there is none. Then
$j\le n-4=N-5$ by~\eqref{momentdefect}.
By~\eqref{momenttrace} and the weight bound for proper varieties
\cite{WeilII}, $|\widehat\psi(m)|\ll_n q^{(-N+j)/2}$.
The terms with $j=0$ contribute $O_n(q^{-N})$ to the fourth moment.
For $j>0$, the contribution at this index is
\[
 \ll_n q^{N-j-1}q^{-2N+2j}=q^{-N+j-1}\le q^{-6}
\]
by~\eqref{momentperv} and the point bound for constructible sets
of bounded complexity.

\medskip\noindent\emph{Small divisors.}
It remains to consider $t+b\le4$, so $t\le3$ and $2t\le n+1$.
By the divisibility argument $A$ is unique projectively and defined
over $k_0$. The frequencies with these parameters number $O_n(q^{t+b})$,
since the projective divisors $A$ have $b$ parameters and the
annihilator has dimension $t$. Choose a rational point at infinity
outside $A$ and dehomogenize there, taking $A$ monic. Reduction
modulo $A$ identifies $V/(AV_{n-t})$ with $k_0[T]/(A)$.

For a projective form $[F]$ its root divisor $D$ on $\PP^1$
has $\psi(F)=(-1)^n\mu(D)$, with $\mu$ the divisor M\"obius
function. Split off the part $R$ of $D$ supported on $A$,
necessarily squarefree for a nonzero contribution. Put
$v=\deg R$, $D=R+E$, and represent $R,E$ by forms $F_R,F_E$ whose
dehomogenizations are monic, denoted $R(T),E(T)$. In particular
a factor at infinity dehomogenizes to $1$. Summing the scalar
multiples of each form leaves the weight
\[
 w_R(E)=q\mathbf 1_{m(F_R F_E)=0}-1
\]
on the finite group $\mathcal G=(k_0[T]/(A))^\times/k_0^\times$.
It is well defined since $E$ is prime to $A$.
For $R=0$ (the empty divisor) the normalized $L^2$ norm of $w_R$
is $O_n(q^{1/2})$, since a nonzero linear functional vanishes on
at most $q^{t-1}$ of the $\gg_n q^t$ units. For $v>0$ use the
trivial bound $q$. Hence the sum of the absolute normalized
Fourier coefficients of $w_R$ is
$O_n(q^{(t+\mathbf 1_{v>0})/2})$ by Parseval and
$|\mathcal G|\ll_n q^{t-1}$.

For every character $\xi$ of $\mathcal G$ the sum
\[
 \sum_{\substack{\deg E=n-v\\E\text{ effective},\ (E,A)=1}}
       \mu(E)\xi(E(T))
     =[z^{n-v}]\frac{1-z}{L(z,\xi)}
     \ll_n q^{(n-v)/2}.
\]
Here $L$ is the ordinary polynomial-ring Dirichlet $L$-function
with modulus $A$ (see \cite{Rosen}), and $1-z$ accounts for
infinity. For the principal character use
$L(z,1)=(1-qz)^{-1}\prod_{P\mid A}(1-z^{\deg P})$ and $n-v\ge3$.

For the remaining characters a Gauss sum suffices.
Extend $\xi$ by zero to nonunits. For $\xi\ne1$, summing over
complete residue systems gives $\deg L\le t-1$ and $L(1,\xi)=0$,
since the monic polynomials of degree $<t$ represent all nonzero
residues up to scalars. This suffices for $t\le2$. For $t=3$ we
have $b=1$, so after translation $A=T^3$. Writing
$L=(1-z)(1-\alpha z)$ and comparing linear terms gives
\[
 -\alpha=1+\sum_{a\in k_0}\xi(T+a)=\sum_{u\in k_0}\xi(1+uT).
\]
Under the truncated logarithm
$1+uT+v'T^2\mapsto (u,v'-u^2/2)$, the group $\mathcal G$ is
additively $k_0^2$. The last sum is therefore either zero or a
quadratic Gauss sum of modulus $\sqrt q$. This gives the asserted
coefficient bound in all cases.
Expanding $w_R$ in characters and summing over $R$ now gives
\[
 |\widehat\psi(m)|\ll_n q^{-N+(n+t)/2}\le q^{-5/2}.
\]
These frequencies contribute $O_n(q^{4-10})$. Finally
$\widehat\psi(0)=0$ by~\eqref{momenttrace} since $X_0=Y$.
\end{proof}

\subsection{Restriction to short shift boxes}\label{sec:short}
Passing from complete moments to short boxes by positivity in all
$N$ variables would lose a factor depending exponentially on $N$.
Instead we complete in seven suitably chosen directions.

\begin{lemma}\label{sharpmoment}
Let $q=p$, $1\le A\le p$, $\beta\in\F_p^\times$. For any $m\in V^\vee$,
\begin{equation}\label{boxmoment}
 A^{-N}\sum_{\|h\|\ll A,\ h\in\Z^N}|C(\beta h,m)|^2
 \ll_n A^{-7}
 \begin{cases} p&m=0,\\1&m\ne0.\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
In the notation of Proposition~\ref{fourthmoment}, let $E_0$ be the
union of the origin and the loci $t+b\le4$ and
$H^{d+N-5}(X_u)_-\ne0$ in the frequency variable $u$. Both have dimension at most four, the
latter by~\eqref{momentperv}. Put $E=\overline{E_0}$.
The set $E$ is invariant under the geometric $\operatorname{GL}_2$,
as are its irreducible components by connectedness. For $m\ne0$
the intersection $E\cap(m-E)$ has dimension at most three. Otherwise
two four-dimensional components $Z,W$ would satisfy $Z=m-W$.
Both are cones, so $Z=\lambda m-W$ for every nonzero scalar
$\lambda$. Thus $Z$ is stable under all translations by multiples
of $m$ and consequently by their $\operatorname{GL}_2$-translates.
These vectors span $V^\vee$ by irreducibility in characteristic
$>n$, a contradiction. Indeed in $V$ the diagonal torus
separates the monomials and the two shears generate them all from
any one, proving irreducibility also for the dual.

Take a linear projection $\pi:V^\vee\to\F_p^7$ in general position.
We specify the conditions and the uniformity of the choice. For each
constructible locus in Proposition~\ref{fourthmoment}, including $E_0$,
of dimension $d'$, require every fiber to have dimension at most
$\max(0,d'-7)$. This holds by intersecting the projective closure
at infinity with the center of projection, whose intersection has
dimension at most $d'-8$ or is empty. For $m\ne0$ require also
\[
 \dim\{(u,v)\in E_0^2:\pi(u+v-m)=0,\ u+v\ne m\}\le1 .
\]
Indeed each such pair imposes seven independent conditions on the
matrix entries, and $\dim E_0^2\le8$. These are generic conditions
by the fiber dimension theorem. Their failure is contained in
a proper closed set of bounded degree. To see uniformity, all the
loci above belong to fixed constructible families by proper base
change and the incidence descriptions. Apply constructibility of
fiber dimension to the matrices and parameters together. In each
fiber the closures of the resulting locally closed pieces have
bounded degree by B\'ezout. The grid bound thus supplies a surjective
matrix with bounded integral entries, independently of $p,m$.

Put $S=\overline{\pi(E_0)}$, and let $T$ be the closure of the projected
locus for $j=N-6$ outside $E_0$. Then $\dim S\le4$, $\dim T\le5$, and
$\dim(S\cap(\pi m-S))\le3$ for $m\ne0$. Indeed the pairs with
$u+v=m$ have dimension at most three by the translation argument,
and taking closures of dense images adds only boundary sets of
dimension at most three. For $a\in\F_p^7$ write
\[
 M(a)=\sum_{\pi u=a}|\widehat\psi(u)|^2
 \ll_n p^{-7}+p^{-6}\mathbf1_T(a)+p^{-5}\mathbf1_S(a).
\]
Indeed $E_0$ and the locus defining $T$ have bounded fibers
and squared Fourier coefficients $O_n(p^{-5})$ and $O_n(p^{-6})$,
respectively.
The $j=0$ contribution is $O(p^{N-7}p^{-N})$, and each other
index $0<j\le N-7$ contributes
$O(p^{\max(0,N-j-8)}p^{-N+j})$ by \eqref{momentperv}.

Let $W$ be the image of the transpose of $\pi$. On any affine
translate of $W$, orthogonality in $h$ followed by Cauchy--Schwarz
within each frequency fiber gives
\[
 \mathbb E_{h\in h_0+W}|C(h,m)|^2
 \le\sum_{a\in\F_p^7} M(a)M(\pi m-a)
 \ll_n \begin{cases}p^{-6}&m=0,\\p^{-7}&m\ne0.\end{cases}
\]
Here the Fourier coefficients in $h$ have moduli
$|\widehat\psi(u)\widehat\psi(m-u)|$. The final inequality follows
by multiplication, using the intersection bound for the two $S$ terms.
Complete the seven columns of $\pi^{\mathsf t}$ with coordinate
vectors to a bounded integral matrix $D$ invertible modulo $p$.
The last $N-7$ coordinates of $\operatorname{adj}(D)h$ are
integers of size $O_n(A)$ and determine the coset of $\beta h$
modulo $W$. Thus the box meets $O_n(A^{N-7})$ cosets after scaling,
with each residue occurring $O_n(1)$ times. Summing on whole cosets proves
\eqref{boxmoment}.
\end{proof}

\subsection{A vanishing criterion at infinity}\label{jointsec}

For a fixed shift $h$ the Fourier transform gives a useful bound
on the number of exceptional frequencies. The sieve also asks
whether the \emph{same} integral frequency can be exceptional at
several primes. To answer this second question we will give a
geometric criterion defined over the integers.

Let $h\ne0$. On the open set $\Delta(x)\Delta(x+h)\ne0$ in $V$
take the sign sheaf of the double cover
$y^2=\Delta(x)\Delta(x+h)$ and extend it by zero to obtain
$\mathcal A_h$. Write $\mathcal L_e$ for the Artin--Schreier sheaf
of $e$. Using geometric cohomology with $\overline{\Q}_3$ coefficients,
define the index
\[
 k(h,m)=2N-\max\left(\{N\}\cup
 \{i:H_c^i(V,\mathcal A_h\otimes m^*\mathcal L_e)\ne0\}\right).
\]
For $k_0$-rational $h,m$ the trace formula and Deligne's weight
bound \cite[3.3]{WeilII} give
\begin{equation}\label{classcost}
              |C(h,m)|\ll_n q^{-k(h,m)/2}.
\end{equation}
The Betti numbers are uniformly bounded. Indeed, apply
\cite[Theorem~6.8, Remark~6.20 and Proposition~7.5]{QST} to the
pullbacks of the Kummer and additive sheaves by polynomials of
bounded degree, their tensor product and compact direct image to a point.

We have $k(h,0)\ge1$. At a general form $x$ having a double root at
a prescribed point away from the roots of $h$, the discriminant
vanishes simply and $x+h$ is squarefree. A double root of $x+h$
elsewhere would impose two more independent linear conditions
with only one free parameter. Thus the sign sheaf has nontrivial
monodromy around this divisor, and duality gives the vanishing of
its top compact cohomology.

For any product $\mathcal I$ of $N$ sets of at most $L$ field
elements each, $L\ge1$, we have
\begin{equation}\label{indexgrid}
       \#\{m\in\mathcal I:k(h,m)=a\}\ll_n L^a\qquad(0\le a\le N).
\end{equation}
For $a<N$ take the Fourier--Deligne transform of $\mathcal A_h[N]$
with shift $[N]$. The input is perverse since the open immersion
is affine \cite[4.1.3]{BBD}, and so is the transform
\cite[1.3.2.3]{Laumon}. Its stalk cohomology in degree $-a$ is the
group in degree $2N-a$ above. Thus the indicated frequencies lie
in a support of dimension at most $a$. The transform has bounded
complexity by \cite[Proposition~7.18]{QST}. Lemma~6.26 there and
its proof give a stratification of bounded total degree on which
its cohomology sheaves are lisse. On each geometric connected
component of a stratum the ranks are constant, so the grid bound
applies. For $a=N$ we use the whole grid.

\begin{lemma}\label{lem:infinity}
For $h,m\ne0$ compactify the graph of $m$ over the affine $t$-line by
\[
 X=\{([x:z],t)\in\PP(V\oplus k_0)\times\A^1:m(x)=tz\},
 \qquad X_\infty=\PP(\ker m)\times\A^1 .
\]
Let $S=S_{h,m}\subset\PP(\ker m)$ be closed in each geometric
fiber, with the family of triples $(h,m,[x])$ for $[x]\in S$
constructible over $\Z[1/6]$. Suppose that in every complex fiber
the graph is locally an analytic product over a disc in $t$
near each point of $X_\infty$ outside $S\times\A^1$. Require
the product to preserve $z=0$ and the open
$\Delta(x)\Delta(x+zh)\ne0$, and to fix $[x]$ on $z=0$.
Then, uniformly in all sufficiently large characteristics,
\[
       \dim S\le N-1-r\quad\Longrightarrow\quad k(h,m)\ge r
       \qquad(1\le r\le N),
\]
where $\dim\varnothing=-1$.
\end{lemma}

\begin{proof}
Use first the sign sheaf $A$ of the same double cover with
coefficients in $\F_3$, again extended by zero. This fixes the
coefficient field independently of $p$. Write $j:V\hookrightarrow X$
for the chart $z=1$, $i:X_\infty\hookrightarrow X$ for its complement
and $K=i^*Rj_*A$. Both $j$ and $m$ are affine. Artin's affine
theorem \cite[Exp.~XIV, Th.~3.1]{SGA4} gives
\begin{equation}\label{affsupport}
 \dim\operatorname{Supp}\mathcal H^b(K)\le N-b,\qquad
 \dim\operatorname{Supp}R^b m_* A\le N-b
\end{equation}
for nonzero sheaves, since restriction to the boundary does not
increase support dimension.

\smallskip\noindent\emph{Lines outside $S$.}
We claim that each $\mathcal H^b(K)$ is constant on the geometric
line $\{[x]\}\times\A^1$ for every $[x]\notin S$.
Over $\C$, comparison for ordinary direct images
\cite[Exp.~XVI, Th.~4.1]{SGA4} reduces this to the analytic assertion.
In the local product, the sign system on the open in $z\ne0$ is
pulled back from a slice since the disc is contractible. Extension
by zero in this chart and ordinary direct image across $z=0$
therefore give the same stalk cohomology along the disc, with the
natural local identifications. The complex line is simply connected.

To pass to finite fields, apply generic base change
\cite[Th.\ finitude, Th.~1.9]{SGAhalf} and Noetherian induction
to the parameters $(h,m)$. On each of finitely many locally closed
strata, the sheaves $R^b j_*A$ and $R^b m_*A$, formed over that
stratum, are constructible and commute with passage to geometric
fibers. In particular all their stalk dimensions over $\F_3$ are
uniformly bounded.

Within each stratum partition the triples $(h,m,[x])$ with
$[x]\in\PP(\ker m)\setminus S$ into locally closed pieces $T$.
On $T\times\A^1$ let $F_b$ be the restriction of $\mathcal H^b(K)$.
Refine the partition by the same theorem for
$\pi:T\times\A^1\to T$ so that $\pi_*F_b$ commutes with passage
to geometric fibers for every $b$. On the line over $u\in T$ the map
$\pi^*\pi_*F_b\to F_b$ now evaluates global sections of $F_b$ on
that line. It is an isomorphism on every complex fiber by comparison
and the preceding paragraph. The supports of its kernel and
cokernel have constructible image in $\operatorname{Spec}\Z[1/6]$
missing the generic point. Only finitely many primes remain,
which proves the claim.

\smallskip\noindent\emph{The additive character.}
Extend scalars to $\F_3(\mu_p)$ and let $\mathcal L$ denote the
reduction of $\mathcal L_e$ over this field. We use the following
consequence of \eqref{affsupport}. Let $Y$ be a variety of dimension $s\ge0$ and $F$
be a constructible $\F_3$-sheaf on $Y\times\A^1$ of uniformly
bounded stalk dimensions with $\dim\operatorname{Supp} F\le N-b$.
For $p$ large,
\begin{equation}\label{twistvan}
 H_c^a(Y\times\A^1,F\otimes\mathcal L(t))=0\qquad(a+b>N+s).
\end{equation}
Indeed $a\le2\min(N-b,s+1)$ for a nonzero group. This leaves only
$b=N-s-1$ and $a=2s+2$. To compute this top cohomology we can pass
to disjoint dense smooth opens of the components of dimension
$s+1$ on which $F$ is lisse. Their complement has dimension at most $s$.

On each such open where $F$ has positive rank, restrict to a
nonempty open of a vertical line. There $\mathcal L$ has monodromy of order $p$, since
$y^p-y=\alpha t$ for some $\alpha\ne0$ gives a connected cover
even after restriction. Choose an element of the geometric fundamental
group of this open in the line acting nontrivially on $\mathcal L$.
It acts on $F$ through a matrix in
$\operatorname{GL}_d(\F_3)$ with $d$ bounded. For large $p$ its
matrix order is prime to $p$. Raising the element to this order gives
a nonidentity scalar on the tensor product. Hence there are no
geometric coinvariants, and duality proves \eqref{twistvan}.

\smallskip\noindent\emph{The boundary term.}
By \eqref{twistvan} and the spectral sequence of cohomology sheaves,
$Rm_*A\otimes\mathcal L$ has no compact cohomology above $N$
(take $Y$ a point). For $K\otimes\mathcal L(t)$ the lines outside
$S$ contribute nothing by compact base change, since a nontrivial
Artin--Schreier sheaf on $\A^1$ is acyclic for compact supports.
Indeed the covering line has only top compact cohomology, with
trivial translation action. On $S\times\A^1$, \eqref{twistvan}
gives vanishing above $N+\dim S$ if $S$ is nonempty.

Twist the triangle $j_!A\to Rj_*A\to i_*K\to$ by $\mathcal L(t)$.
As $X\to\A^1$ is proper with composite $m$ on $V$, the projection
formula gives the exact segment
\[
 H_c^{a-1}(X_\infty,K\otimes\mathcal L(t))
 \longrightarrow H_c^a(V,A\otimes m^*\mathcal L)
 \longrightarrow H_c^a(\A^1,Rm_*A\otimes\mathcal L).
\]
Both outside terms vanish for $a>2N-r$, including when $S$ is empty.

Finally take the natural lattice $\mathcal T$ in
$\mathcal A_h\otimes m^*\mathcal L_e$ over the integers of
$\Q_3(\mu_p)$. This extension is unramified and reduction preserves
the order of the additive character. Thus $\mathcal T/3$ is the
twisted sheaf just considered. For $a>2N-r$ the injection
$H_c^a(V,\mathcal T)/3\hookrightarrow H_c^a(V,\mathcal T/3)$,
finite generation and Nakayama's lemma give the asserted vanishing.
\end{proof}

\subsection{Moving root clusters}

We describe the exceptional set at infinity in terms of multiple
roots. A multiple root of $x_0$ is called \emph{fixed} if it is a
root of $h$, and \emph{moving} otherwise. For $u\in\PP^1$ let
$L_u$ be a linear form vanishing at $u$. For a form $D$ of degree
$d\le n$ write
\[
                  D^\perp=\{m:m(DV_{n-d})=0\}.
\]
All roots and dimensions in the construction are geometric.

Choose distinct roots $u_i$ of $h$ and prescribe multiplicities
$\lambda_i\ge2$ for them in $x_0$. Prescribe also multiplicities
$\mu_j\ge2$ for moving roots $v_1,\ldots,v_l$. Either list may be
empty. Write
\[
 F=\prod_i L_{u_i}^{\lambda_i},\quad
 B_0=F\prod_{j=1}^l L_{v_j}^{\mu_j-1},\quad
 c=\deg B_0,\quad a=n-c-l\ge0 .
\]
For this pattern use the projective parameter space
\begin{equation}\label{rootspace}
 (\PP^1)^l\times\PP V_a\longrightarrow\PP V,\qquad
 ((v_j),[R])\longmapsto [x_0]=[F R\textstyle\prod_j L_{v_j}^{\mu_j}].
\end{equation}
Its dimension is $N-1-c$. We allow collisions and arbitrary residual factors $R$. The labels
refer to the general member. We call these the ordinary patterns.

For $h,m\ne0$ define $S_{h,m}$ by taking the union of the images
in \eqref{rootspace} subject to the closed conditions
\begin{equation}\label{eq:flowcrit}
       m\in B_0^\perp\quad(c\le4),\qquad
       m(x_0)=0\quad(c\ge5).
\end{equation}
In the first case $B_0\mid x_0$, so both images lie in $\PP(\ker m)$.
There is one additional contribution. For every root $u$ of $h$
of multiplicity exactly four, put
\begin{equation}\label{eq:resonance}
 E_u=\langle h\rangle+L_u^6 V_{n-6},\qquad
 \text{include }\PP E_u\text{ in }S_{h,m}\text{ if }m(E_u)=0 .
\end{equation}
We will see why this space occurs when we move a quadruple root.
For fixed $h$ there are only finitely many choices of the $u_i$.
Thus $S_{h,m}$ is closed by properness, and the family is
constructible over $\Z[1/6]$ by elimination. Set
\[
 r(h,m)=\min\{6,\codim_{\PP V}S_{h,m}\},
 \qquad r(h,m)=6\quad\text{if }S_{h,m}=\varnothing .
\]

\begin{lemma}[Exceptional directions]\label{lem:flow}
For nonzero $h,m$ we have $r(h,m)\ge2$ and, in all sufficiently
large characteristics, $k(h,m)\ge r(h,m)$. For $2\le j\le5$ the
locus $r(h,m)\le j$ has frequency fibers over $h$ of dimension at
most $j$. Its projection to frequency space has dimension at most
$j+\lfloor j/2\rfloor$. These dimension bounds hold also in
characteristic zero.
\end{lemma}

\begin{proof}
\emph{Choosing a direction.}
Over $\C$ take $[x_0]\in\PP(\ker m)\setminus S_{h,m}$. Use
the actual multiplicities of all its multiple roots, so that in
\eqref{rootspace} they are distinct and $R$ is squarefree and
prime to them. Necessarily $c\le4$ and $m\notin B_0^\perp$.
We need a multiple $BW$ of $B_0$ with $m(BW)\ne0$ that deforms
to a vector field preserving both discriminant loci.

Take $B=B_0$ unless there is a fixed root $u$ of multiplicity
three or four. There can be only one such root, and then we
first try $B=B_0L_u$. In both cases
\[
                BV_{n-\deg B}+\langle x_0\rangle=B_0V_{n-c},
\]
since in the second case $x_0/B_0$ is nonzero at $u$.
There is one exception to this choice. If $x_0,h$ both have
multiplicity four at $u$ and $x_0\in E_u$, take $B=L_u^6$.
Here $x_0$ is a nonzero multiple of $h$ modulo $L_u^6$, so
$BV_{n-6}+\langle x_0\rangle=E_u$ and $m(E_u)\ne0$ by
\eqref{eq:resonance}. Since $m(x_0)=0$, in every case we can
choose $W\in V_{n-\deg B}$ with $m(BW)\ne0$.

\smallskip\noindent\emph{A flow along the graph.}
Choose the point at infinity away from the roots of $x_0,h$ and
work in the chart where $x$ is monic. On disjoint discs about
the multiple roots $u$ of $x_0$ use the following holomorphic
functions of $T$ and $(x,z)$. Primes denote differentiation in $T$.
\[
 J_u=
 \begin{cases}
 x'-xh'/h & u\ \text{moving},\\
 (T-u)(x'-xh'/h) & u\ \text{fixed of multiplicity four in }x_0,\
                         B=L_u^5,\\
 x'(x'+zh') & \text{otherwise}.
 \end{cases}
\]
At $(x_0,0)$ the order of $J_u$ at $u$ is at most the exponent
of $L_u$ in $B$. For the first and last cases it is respectively
$\lambda-1$ and $2\lambda-2$ for a root of multiplicity $\lambda$.
In the middle case write $s=T-u$, $x_0=s^4 f$, $h=s^b g$ with
$f,g$ units. At the given point
\[
            J_u=s^4\big((4-b)f+s(f'-fg'/g)\big).
\]
For $b\ne4$ the order is four. For $b=4$ the derivative
$(f/g)'(0)$ vanishes precisely when $x_0\in E_u$. This explains
the exceptional choice of $B$ above. In the middle case the order
is therefore at most five.

Replace each monic factor $(T-u)^e$ of $B$ by the monic
Weierstrass polynomial of $J_u$ times a power of $T-u$ to make
its degree $e$. Taking the $L_u$ monic, we get a product $B_{x,z}$ depending
holomorphically on $(x,z)$ and specializing to $B$. Put
$U=B_{x,z}W$, let $a_U$ be its coefficient of $T^n$, and set
$\rho=z/m(U)$. The field
\[
           \dot t=1,\qquad \dot x=\rho(U-a_U x),\qquad \dot z=-\rho a_U z
\]
is holomorphic near the boundary point since $m(BW)\ne0$.
It preserves the monic chart and is tangent to $m(x)=tz$ since
$\rho m(U)=z$. On $z=0$ it fixes $[x]$.

It remains to check the two polynomials $P=x,x+zh$. In the first
two cases $U=w(x'-xh'/h)$ with both $w$ and $wh'/h$ holomorphic.
Indeed $J_u$ divides $U$ locally, and the factor $T-u$ in the
second case cancels the pole. Along $\dot T=-\rho w$ we obtain
\[
                     \dot P=-\rho(a_U+wh'/h)P
\]
for both polynomials. In the last case $P'$ divides $U$ locally.
For each polynomial separately take $\dot T=-\rho U/P'$,
giving $\dot P=-\rho a_U P$. Thus in each disc the roots of either
polynomial are transported by a local change of coordinate, with
the polynomial multiplied by a unit. The changes of coordinate
need not coincide. All other roots remain simple after shrinking
the neighborhood. The flow and its inverse now give the product
required by Lemma~\ref{lem:infinity}, proving $k\ge r$.

\smallskip\noindent\emph{Counting directions.}
For $r(h,m)\le j\le5$, one of the images defining $S_{h,m}$
has dimension at least $N-1-j$. If this image comes from \eqref{rootspace}, then
$c\le j$. For $c\le4$ the incidence in the parameters of
\eqref{rootspace} and $m$ has dimension at most
\[
                   (N-1-c)+c=N-1,
\]
since $\dim B_0^\perp=c$ even at collisions. Its fiber over $m$
must have dimension at least $N-1-j$, so the possible $m$ have
dimension at most $j$. When $j=1$, $c=0$ forces $m=0$ and $c=1$
would force $m$ to kill $L_vV_{n-1}$ for every $v$, again impossible.

If $c\ge5$, necessarily $c=j=5$. The hyperplane condition must
hold on all of \eqref{rootspace}, by irreducibility and dimension.
Its image spans $FV_{n-\deg F}$, since after removing $F$ we can
specialize to every pure power, and these span in characteristic
zero or $>n$. Thus $m\in F^\perp$, of dimension at most five.
For either type of ordinary pattern the bound for a given choice
of fixed roots is independent of the rest of $h$. Varying these
roots adds at most $\lfloor j/2\rfloor$ parameters.

Finally $E_u$ has codimension five, so $\PP E_u$ has the
required dimension only for $j=5$. At fixed $h$ its annihilator
has dimension five. As $h$ varies these frequencies still annihilate
$L_u^6V_{n-6}$, giving at most $6+1=7$ dimensions. This proves
all assertions.
\end{proof}

\subsection{The exceptional sets over the integers}\label{sec:except}

The conditions $r(h,m)\le j$ are constructible over $\Z[1/6]$
by constructibility of fiber dimension. They are unchanged under
independent nonzero scalings of $h,m$. This allows us to compare
$r$ for an integral pair and for its reductions. No such comparison
for $k$ will be needed.

For $2\le j\le5$ keep the pairs for which an ordinary pattern
with at most one fixed root contributes an image of dimension
at least $N-1-j$. Let $Z_j$ be the closure over $\Q$ of their
projection to frequency space. The proof of Lemma~\ref{lem:flow}
gives $\dim Z_j\le j+1$. Clear denominators in homogeneous
equations defining this cone. Their reductions contain the
corresponding projected loci in all large characteristics, since
a violation is constructible and has empty generic fiber. The
dimension bound persists by upper semicontinuity on the
projectivizations.

Each $Z_j$ is invariant under $\operatorname{GL}_2$ by construction,
as are its geometric components by connectedness. None of positive
dimension is linear, by irreducibility of $V^\vee$ and $j+1<N$.
Thus each irreducible component over $\Q$ of the projectivization
has degree at least two and dimension at most $j$. These varieties
are fixed for given $n,j$, so Salberger's dimension growth theorem
\cite[Theorem~0.1]{Sal} gives
\begin{equation}\label{rationalcone}
 \#\{m\in\Z^N\cap Z_j:\|m\|\le L\}\ll_{n,\eps} L^{j+\eps}\qquad(L\ge1)
\end{equation}
by summation over contents.

Suppose $r(h,m)=j\le5$. Choose an image in $S_{h,m}$ of
dimension $N-1-j$. Apart from the patterns defining $Z_j$, it can
arise in only three ways.
\begin{enumerate}
\item For $j=4$, two fixed double roots give $m\in(G^2)^\perp$,
where $G$ is a squarefree quadratic dividing $h$ geometrically.
\item For $j=5$, two fixed roots of multiplicities three and two
give $m\in(\ell_1^3\ell_2^2)^\perp$ with distinct projective linear
forms $\ell_1,\ell_2$ dividing $h$.
\item If the chosen image is $\PP E_u$ in \eqref{eq:resonance},
then $j=5$ and $h$ has a root of multiplicity four.
\end{enumerate}
Indeed, two fixed roots already cost four in $c$. If both are
double, a further moving double root makes $c=5$ and forces
$m\in(G^2)^\perp$ by the span argument. But then the pattern
with just the two fixed double roots puts all of $\PP(G^2 V_{n-4})$
in $S_{h,m}$, giving $r\le4$. In the last case the dimension
requirement matters. Evaluation at $u$ annihilates $E_u$ but
gives $r=2$ by the fixed double root at $u$.

\section{A square sieve for binary forms}\label{sieveapp}

Fix $n\ge6$ and put $N=n+1$. We first count forms in a prescribed
discriminant squareclass and a prescribed residue class of the
coefficients. The residue class restriction lets us sum over the
products of ramified primes of odd index at least three.

\begin{proposition}\label{allforms}
Let $s\ne0$ be an integer, $1\le d\le H^{3/5}$ an integer and
$a\in\Z^N$. Uniformly in these parameters, with $B=H/d$, we have
\[
 \#\{F\in\Z^N:\|F\|\le H,\ F\equiv a\bmod d,\
            s\Delta(F)\text{ is a nonzero square}\}
 \ll_n B^{n-1/62}(\log B)^3.
\]
\end{proposition}

We use the square sieve \cite{HB,HBP} and $q$-van der Corput
differencing as in \cite{AC}. The main point will be to average the exceptional
frequencies over the primes before estimating their contribution.
This separates conditions holding in characteristic zero from
those that appear only upon reduction.

\subsection{The choice of primes}
Choose the representative $\|a\|\le d$ and write $F=a+dx$, so
$\|x\|\le2B$. Replace $s$ by its signed squarefree part. If a
solution exists, this part divides $\Delta(F)$, so $|s|\ll_n
H^{2n-2}$. Since $B\ge H^{2/5}$, both $d$ and $|s|$ are
polynomially bounded in $B$.

We will expand a moment involving two primes of size $B^\xi$ and
four of size $B^\zeta$, where $\xi>\zeta$. The target saving after
squaring is $2\xi+4\zeta$. Translation by the product of the larger
pair leaves shifts of size $B^{1-2\xi}$. Completing in seven
directions gives a saving $7(1-2\xi)$. At the other end of the
argument, frequencies of size $B^{4\zeta-1}$ and cohomological
index $k\ge6$ give a saving of at least $6(1-2\zeta)$ by a
fourth moment. Balancing these three quantities gives
\[
 7(1-2\xi)=2\xi+4\zeta=6(1-2\zeta),\qquad
 (\xi,\zeta)=(44/124,41/124).
\]
For nonzero frequencies the smaller indices will give a strictly
larger saving.

Set $X=B^{1/124}$. For $u=44,41$ let $\mathcal P_u$ be the primes
in $[X^u,2X^u]$ not dividing $sd$ and write $P_u=\#\mathcal P_u$.
For $B$ sufficiently large the sets are disjoint and
$P_u\gg_n X^u/\log X$. Define
\[
 \psi_p(x)=\chi_p(s\Delta(a+dx)),\qquad
 A_u(x)=P_u^{-1}\sum_{p\in\mathcal P_u}\psi_p(x),\qquad
 \langle f\rangle=B^{-N}\sum_{x\in\Z^N} W(x/B)f(x),
\]
where $W$ is a fixed smooth nonnegative compactly supported majorant
of $[-2,2]^N$. Every solution has $A_u(x)\ge1/2$, since only $O_n(1)$
primes of these sizes can divide $s\Delta(F)\ne0$. Hence it suffices
to bound $2^6B^N\langle A_{44}^2 A_{41}^4\rangle$.

For $0\le i\le1$, $0\le j\le2$ put $v=44i+41j$.
Let $P$ be the product of $2i$ distinct primes from $\mathcal P_{44}$
and $2j$ distinct primes from $\mathcal P_{41}$, sampled uniformly.
Our goal is
\begin{equation}\label{target}
 \mathbb E_P |\langle\psi_P\rangle|\ll_n X^{-v},
 \qquad \psi_P=\prod_{p\mid P}\psi_p.
\end{equation}
Indeed, let $T_{u,l}$ be the sum of products of $\psi_p(x)$
over ordered distinct $2l$-tuples from $\mathcal P_u$, divided by
$P_u^{2l}$. Pointwise we have
\[
 A_u^2=T_{u,1}+O(P_u^{-1}),\qquad
 A_u^4=T_{u,2}+O(P_u^{-1}A_u^2+P_u^{-2}).
\]
For the fourth power a single pair equality gives at most
$P_u^{-1}A_u^2$ upon summing the two unrestricted indices.
Intersections of two different equalities cost $O(P_u^{-2})$.
Expanding $T_{44,i}T_{41,j}$ in terms of the two powers and using
\eqref{target}, induction on $i+j$ now gives
\[
 \langle A_{44}^{2i}A_{41}^{2j}\rangle\ll_n
 X^{-v}(\log X)^{i+j}.
\]
Here $T_{u,0}=1$. Since $44+2\cdot41=126$ and $X^{126}=B^{1+1/62}$,
this proves Proposition~\ref{allforms} once we have \eqref{target}.

\subsection{Translation and completion}
The case $i+j=0$ is immediate. For $i+j=1$ the modulus is $O(X^{88})$.
The complete mean is zero by \eqref{momenttrace} at zero and
invertibility of $d$. Poisson summation gives arbitrary power saving.
For $i+j\ge2$ write $P=DQ$ and put $A=B/D$, $L=Q/B$, choosing $D$
below with $A\ge1$. Translation and completion give
\begin{equation}\label{completion}
 |\langle\psi_P\rangle|^2\ll_n A^{-N}+
 A^{-N}\!\!\sum_{\substack{\|h\|\ll A\\h\ne0}}
 \ \sum_{m\in\Z^N}(1+\|m\|/L)^{-T}
       \prod_{p\mid Q}|C_p(dDh,b_pm)|,
\end{equation}
where $b_p=(dQ/p)^{-1}\bmod p$, $C_p$ is $C$ over $\F_p$
for the character $e_p$, and $T$ can be arbitrarily large with an
implied constant depending on it.

To see this, average the translates by $Du$ of the entire
summand with $u$ uniform in $[0,A]^N\cap\Z^N$. The factor
$\psi_D(x)=\prod_{p\mid D}\psi_p(x)$ is unchanged.
Cauchy--Schwarz in $x$ on the common box of volume $O_n(B^N)$
removes it. On expanding the square and undoing one translation
we obtain shifts $h$ of individual weight $O_n(A^{-N})$, with
$h=0$ costing $O_n(A^{-N})$. For each other shift apply Poisson
summation modulo $Q$ with weight $W(y)W(y+h/A)$, whose Fourier
transform has uniform rapid decay. By the Chinese remainder theorem
the local additive frequency at $p\mid Q$ is $(Q/p)^{-1}m$.
Changing variables to $a+dx$ modulo $p$ changes the shift to $dDh$
and the frequency to $b_pm$, up to a constant phase. The two
copies of the twist by $s$ cancel. This gives \eqref{completion}.

\smallskip\noindent
\emph{Four prime factors.}
Split each pair of primes of the same size between $D$ and $Q$.
Then $D,Q\asymp X^v$ with $v\le85$, so
$A\gg X^{39}$ and $L\ll X^{-39}$. Rapid decay makes the
contribution of $m\ne0$ negligible. For $p\mid Q$ we have
\[
 A^{-N}\sum_{\|h\|\ll A}|C_p(dDh,0)|^2\ll_n X^{-229}.
\]
Indeed for $A\le p$ use \eqref{boxmoment}, which gives
$O_n(A^{-7}p)\ll_n X^{-273+44}$. For $A>p$ complete the box
and use Proposition~\ref{fourthmoment}, giving $O_n(p^{-6})$.
Cauchy--Schwarz between the two primes proves \eqref{target},
since $2v\le170$ and $A^{-N}\ll X^{-273}$.

\subsection{The six-prime average}
Now $D$ is the product of the two larger primes. With $P_0=X^{41}$
we have
\[
 A\asymp X^{36},\quad L\asymp X^{40},\qquad
 Q=p_1p_2p_3p_4,\quad P_0\le p_i\le 2P_0 .
\]
By Cauchy--Schwarz it suffices to save $X^{-252}$ on averaging
\eqref{completion} over the four smaller primes, keeping $D$ fixed.
The diagonal $A^{-N}$ meets this bound. Below we write
$\mathcal C_i=|C_{p_i}(dDh,b_{p_i}m)|$. The normalized shift sum
will always be over $0<\|h\|\ll A$, so every shift stays nonzero
modulo the four primes. For $m=0$ use the pointwise bound
$\mathcal C_i\ll_n P_0^{-1/2}$ on two factors and
Cauchy--Schwarz with \eqref{boxmoment} on the other two, giving
$O_n(A^{-7})$.

For nonzero frequencies set $L_0=X^{40}$. We sum over boxes
$0<\|m\|\le R L_0$ with $R=1,2,4,\ldots$, weighted by $O_T(R^{-T})$.
The part with $R>X^{1/2}$ is $O_{n,C}(X^{-C})$ for any fixed $C$
if $T$ is sufficiently large, even with $\mathcal C_i\le1$.
For the remaining boxes $2RL_0<P_0$, so reduction is injective at
each prime. For a fixed tuple of primes and a fixed nonzero $m$
in such a box, Cauchy--Schwarz gives
\begin{equation}\label{twofactors}
 A^{-N}\sum_h\mathcal C_i\mathcal C_l\ll_n A^{-7}\qquad(i\ne l)
\end{equation}
by \eqref{boxmoment}. Although $b_{p_i}$ depends on the other primes,
all conditions on $r$ are unchanged by the scalings in the local sum.
Thus for each $R$ our task is to show that
\begin{equation}\label{avgnonzero}
 \mathbb E_{p_1,\ldots,p_4}\, A^{-N}\sum_h
 \ \sum_{0<\|m\|\le RL_0}\prod_{i=1}^4\mathcal C_i
 \ll_n R^{O_n(1)} X^{-252},
\end{equation}
where the primes are distinct. In the bounds that follow we
suppress powers $R^{O_n(1)}$, absorbed by the weight. In particular,
a bound $O_n(L_0^a)$ for a grid count allows a factor $R^a$.

Write $j_i=r(h,m)$ over $\overline{\F}_{p_i}$ and $g=r(h,m)$ over
$\C$. The condition $j_i\ne g$ is possible for only $O_n(1)$ primes
for each fixed pair of integer vectors. Indeed membership in our
constructible sets is tested by Boolean combinations of finitely
many integral polynomial equalities. All nonzero values are of size
$B^{O_n(1)}$, so only boundedly many primes of size $P_0$ divide
any of them. The same assertion holds for the cones $Z_j$.
By \eqref{classcost} we have $\mathcal C_i\ll_n P_0^{-j_i/2}$.
In particular, for a fixed integral pair and a uniform prime
$p\in\mathcal P_{41}$ write $j_p^*=r(h\bmod p,m\bmod p)$. Then
\begin{equation}\label{rare}
 \Pr(j_p^*\ne g)\ll_n P_0^{-1}\log X.
\end{equation}
Products of
nonnegative majorants depending on the primes separately may be
averaged independently at a bounded cost. Indeed, after applying
the majorants one can drop the distinctness restriction, and the
proportion of distinct tuples tends to one. We use this only for
the pointwise bounds. When we use \eqref{twofactors}, we first
sum over shifts with the whole tuple fixed.

\subsection{Exceptional shifts and frequencies}
We prove \eqref{avgnonzero} by separating the indices $j_i$ at
the four primes from the characteristic-zero index $g$.

\smallskip\noindent\emph{Small local indices.}
Sum over the $4!$ possible orders, writing $j_1\le\cdots\le j_4$
in each case after relabeling. Since the order depends on $h,m$,
we use it for the pointwise estimates and then drop the order
restriction before applying \eqref{twofactors}. Fix $\eps=1/40$, so $L_0^\eps=X$ and $L_0/P_0=X^{-1}$.
If $j=j_1=2$ or $3$, then $m\bmod p_1\in Z_j$,
giving $O_n(L_0^{j+1})$ frequencies by the grid bound.
If $j_3\ge j+1$, \eqref{twofactors} on the first two factors gives
$\ll_n A^{-7}(L_0/P_0)^{j+1}$. If $j_3=j$, then $m$ also lies on
$Z_j$ modulo $p_3$. For $m\in Z_j(\Q)$, \eqref{rationalcone} gives
$\ll_{n,\eps} A^{-7} L_0^{j+\eps}P_0^{-j}$.
Otherwise for fixed $p_1,m$ only $O_n(1)$ choices of $p_3$ remain.
Apply \eqref{twofactors} for each tuple and then average. The bound is
\[
 \ll_n A^{-7}L_0^{j+1} P_0^{-j-1}\log B\ll_n X^{-252}.
\]
From now on all $j_i\ge4$. For any $2\le j\le5$, if $m\in Z_j(\Q)$
and $g=j$, two factors can still be bounded by \eqref{twofactors}.
For $j\le4$ the other two cost $O_n(P_0^{-j})$, so the bound is
$\ll_{n,\eps} A^{-7} L_0^{j+\eps} P_0^{-j}$ by \eqref{rationalcone}.
For $j=5$ the two other factors may have index four at primes
depending on $h$. We return to this case below.

\smallskip\noindent\emph{Index four in characteristic zero.}
For $g\le4$ it remains to consider $g=4$ and $m\in(G^2)^\perp$
with $G$ squarefree quadratic dividing $h$. If $[G]$ is rational
take a primitive representative of height $U$. The integral
annihilator lattice has rank four and determinant
$\asymp_n U^{2(N-4)}$. Indeed multiplication by $G^2$ on integral
forms of degree $n-4$ has saturated image by Gauss's lemma,
and all its singular values are $\asymp_n U^2$ by \eqref{mult}.
A saturated lattice and its integral orthogonal complement have
equal determinants, by the Hodge star on primitive exterior products.

If the frequencies in the box span rank four in this lattice,
successive minima bound their number by a constant times
$(RL_0)^4/U^{2(N-4)}$. Summing over all primitive quadratics gives
\[
 \ll_n (RL_0)^4\sum_{U\ge1\ \mathrm{dyadic}} U^{3-2(N-4)}
 \ll_n (RL_0)^4
\]
since $N\ge7$. This list of frequencies is independent of $h$.
Using \eqref{twofactors} and $P_0^{-4}$ on the other factors gives
$\ll_n A^{-7}L_0^4P_0^{-4}\ll_n X^{-256}$.
In smaller rank there are $O_n(L_0^3)$ choices per $h$ up to the
understood factor in $R$, since a nonzero $h$ has boundedly many
quadratic divisors up to scalar. The number of $h$ divisible by
a rational quadratic is $O_n(A^{N-2})$, by summing
$U^3(A/U)^{N-2}$ over dyadic $U\ll A$. The contribution is
$\ll_n A^{-2}L_0^3 P_0^{-8}\ll_n X^{-280}$.

If $[G]$ is not rational take a distinct conjugate $[G']$.
For forms $D_1,D_2$ of degree $d$ we have
\[
 \dim(D_1^\perp\cap D_2^\perp)
 =\max\{\deg\gcd(D_1,D_2),2d-N\},
\]
by counting multiples of their least common multiple.
Apply this to $G^2,(G')^2$. The supports must be disjoint. Otherwise a common factor $\ell$
would give $m\in(\ell^2)^\perp$ and $\ell\mid h$. The pattern with
a single fixed double root then gives $g\le2$, contrary to $g=4$.
The intersection thus has dimension at most one, giving
$\ll_n L_0 P_0^{-8}$ since each $h$ has only boundedly many
quadratic divisors up to scalar.

\smallskip\noindent\emph{Index five in characteristic zero.}
For $g=5$ and $j_i\ge4$, the mean of each pointwise majorant,
restricted to indices at least four, is by \eqref{rare}
\[
 \mathbb E_p\big[\mathbf1_{j_p^*\ge4}P_0^{-j_p^*/2}\big]
 \ll_n P_0^{-5/2}+P_0^{-2}(\log X)/P_0\ll_n P_0^{-5/2}.
\]
Consider the case of two fixed roots of multiplicities three
and two. The decisive distinction is whether the \emph{unordered}
pair is rational. If $[\ell_1\ell_2]$ is rational, a primitive integral
quadratic divides $h$, even when the two roots are conjugate.
This costs $O_n(A^{N-2})$ shifts as above. The same bound holds
for the last case of Section~\ref{sec:except} since a root of multiplicity four imposes
codimension three on $h$. Each shift allows $O_n(L_0^5)$
frequencies by Lemma~\ref{lem:flow} and the grid bound.
These contributions are $\ll_n A^{-2}L_0^5P_0^{-10}\ll_n X^{-282}$.

If $[\ell_1\ell_2]$ is not rational, choose a Galois conjugate whose support
differs from that of $\ell_1\ell_2$. Such a conjugate exists since the roots
of $h$ are algebraic. The divisor $\ell_1^3\ell_2^2$ and its conjugate
share at most one root, so their gcd has degree
at most three. The integral frequency $m$ annihilates the multiples
of both. The intersection formula bounds its space by
$\max(3,10-N)=3$ dimensions. For each $h$ there are only
$O_n(1)$ choices of roots, so the contribution is
$\ll_n L_0^3P_0^{-10}=X^{-290}$.

It remains here to handle $m\in Z_5(\Q)$ with $g=5$. If at most two
local indices are four, apply \eqref{twofactors} to the two smallest,
giving $\ll_{n,\eps} A^{-7}L_0^{5+\eps}P_0^{-5}$. If at least three
are four, fix one prime of index four. For each $h$ it leaves
$O_n(L_0^4)$ frequencies. The fixed prime costs $O_n(P_0^{-2})$.
By \eqref{rare} the next two primes of index four each cost
$O_n(P_0^{-3}\log B)$ on averaging. For the last prime retain
only the condition that its index be at least four. The mean
bound above gives $O_n(P_0^{-5/2})$ even if the original sum
was restricted to four indices equal to four. The bound is
$\ll_n L_0^4 P_0^{-21/2}(\log B)^2\ll_n X^{-252}$.

\smallskip\noindent\emph{The remaining pairs.}
Finally let $g=6$. At fixed $h,m$ the mean of the majorant over
indices at least four is $O_n(P_0^{-3}\log B)$, since by
\eqref{rare} the exceptional primes cost
$O_n(P_0^{-2}P_0^{-1}\log B)$.
If the smallest index $j$ is four or five, fix the prime attaining
it. For each $h$ the grid bound leaves $O_n(L_0^j)$ frequencies.
Averaging over the other three primes gives
\[
 \ll_n L_0^j P_0^{-j/2-9}(\log B)^3\ll_n X^{-252}.
\]
Suppose now $j_i=6$ for all four primes. Fix the tuple and the
shift $h$, and at $p_i$ put $h'=dDh$, $m'=b_{p_i}m$. By invariance
of the geometric index,
\[
         k(h',m')\ge r(h',m')=r(h,m)=6
                  \qquad\text{over }\overline{\F}_{p_i}.
\]
We apply \eqref{indexgrid} directly at $h'$ to the grid of the
$m'$. Its coordinate sets still have size $O(RL_0)$ because
$b_{p_i}$ is a unit and reduction is injective on the box.
By \eqref{classcost}, suppressing powers of $R$ as before,
\[
 \sum_{\substack{0<\|m\|\le RL_0\\ j_i=6}}\mathcal C_i^4
 \ll_n\sum_{a=6}^N L_0^a P_0^{-2a}\ll_n X^{-252}.
\]
Indeed $L_0/P_0^2=X^{-42}$, so the first term gives the required
saving without a logarithmic loss. H\"older's inequality in $m$
for the four factors, followed by the normalized shift sum, proves
\eqref{avgnonzero}. Summing the rapidly decreasing weights proves
\eqref{target}, and hence Proposition~\ref{allforms}. \hfill$\square$

\subsection{The product of primes of index one}

\begin{proof}[Completion of the proof of Theorem~\ref{ramprod}]
Let $n\ge6$.
Suppose $R_n(F)=r$ and put
\[
 d=\prod_{\substack{p>n,\ j_p\ge3\\ j_p\ \mathrm{odd}}}p.
\]
By \eqref{inertia} the signed squarefree part of $\Delta(F)$ is
$s=trd$ for some signed squarefree $t$ supported on the primes
at most $n$. There are $O_n(1)$ possibilities for $t$.
Also $i_p\ge3$ at every $p\mid d$. By the codimension-three
condition in Section~\ref{ram} and the Chinese remainder theorem,
for any $D\mid d$ these restrictions at the primes dividing $D$
allow at most $C_n^{\omega(D)}D^{N-3}$ residue classes modulo $D$,
where $\omega(D)$ counts the distinct prime factors.

For $d\le H^{3/5}$ apply Proposition~\ref{allforms} in every
allowed class modulo $d$ with $s=trd$. Summing gives
\[
 \ll_n H^{n-1/62}(\log H)^3
       \sum_{d\ge1}\frac{C_n^{\omega(d)}}{d^{2-1/62}}
 \ll_n H^{n-1/62}(\log H)^3,
\]
since $C_n^{\omega(d)}\ll_{n,\eps}d^\eps$. This bound is uniform
in $r$.

If $d>H^{3/5}$, multiply its prime factors in increasing order
until the product first exceeds $H^{3/5}$. Write $D$ for the
product just before this step. The next prime exceeds
$Y=H^{3/5}/D$, with $1\le Y\le H/D$. For each fixed $D$ apply
Lemma~\ref{ek} with $j=3$ in each allowed class modulo $D$.
The resulting bound is
\[
 \ll_n H^{o(1)}D^{N-3}(H/D)^N Y^{-2}
       =H^{N-6/5+o(1)}/D.
\]
Summation over $D\le H^{3/5}$ gives $O_n(H^{n-1/5+o(1)})$,
proving \eqref{rambound}. Summing this bound over
$r\le H^{1/3000}$ proves \eqref{ramshort}, since
$1/62-1/3000>1/64$.
\end{proof}

\subsection*{Use of AI}
OpenAI's ChatGPT was used in developing, checking
arguments, and searching the literature.

\end{document}